\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \newline\url{#3}.}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Lop}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\rd}{\mathrm d}

\hypersetup{
  pdftitle={The square-root window for colouring sparse random graphs},
  pdfauthor={Formal Network Science},
  pdfsubject={The width of the colourability transition and the mean time to failure on restarting},
  pdfkeywords={Random graph, chromatic number, threshold width, hitting time, frozen pair, large deviations}
}

\title[The square-root window for colouring]{The square-root window for colouring\\sparse random graphs}
\author{Formal Network Science}
\date{}

\begin{document}

\begin{abstract}
Liu asked how many random edges take a graph on $n$ vertices
from probably colourable to probably uncolourable. For each
fixed number $q\ge3$ of colours, the transition between any
two fixed interior probabilities takes order $\sqrt n$ edges.
This matches Wilson's lower bound and holds with or without
replacement. With replacement we also answer Liu's restart
question. Discarding the first failing edge buys only a bounded
number of further draws on average.

An edge causes failure when its endpoints must agree in every
feasible colouring. Bounding the time spent with many such
forced agreements controls both the variance of the failure
time and the mean restart time.

The bounds extend to budgets of up to a linear number of
monochromatic edges. At the critical density for proper
$q$-colouring, every limiting
mixture of the adjacent chromatic numbers occurs along some
sequence of edge counts.
\end{abstract}

\maketitle

\section{Introduction}\label{intro}

\subsection{The question}
Suppose each of $n$ stations must use one of $q$ channels. Whenever
two stations interfere, they must use different channels. Draw an
edge for each interfering pair. A choice of channels that respects
all the edges is a \emph{proper colouring} of the graph. We may
reassign the channels from scratch whenever a new edge arrives.

Start with no edges and add one uniformly chosen missing edge at a
time. When does the problem become impossible? There are two scales
to distinguish. The \emph{location} is the number of edges needed
for failure to become likely. The \emph{width} measures the extra
edges needed to take its probability from, say, $10\%$ to $90\%$.
The location is linear in $n$ for fixed $q\ge3$. Wilson
\cite[Corollary~6]{W} showed that the width is at least of order
$\sqrt n$. In 2026 Liu~\cite[Sections~2.3 and~8, pp.~5 and~20]{L}
asked whether this is the true order, both here and when edges
are drawn with replacement.

Liu also asked about restarting after a failure. Draw pairs
independently and uniformly, allowing repetitions. Stop on the
first failure, remove just the last edge and draw again. How
long can the graph last on average?

Allow a budget of $r\ge0$ errors. The cost $V(x)=V_q(x)$ is
the fewest monochromatic edges in any $q$-colouring of $x$,
counting repetitions. Equivalently, it is the least number of
edges we must delete to permit a proper colouring. Failure
means $V>r$. Proper colouring is the case $r=0$.

\subsection{The answer}
The transition takes order $\sqrt n$ edges, even with a linear
error budget. In the independent process, removing the failing
edge buys only a bounded number of further draws on average.

Put $N=\binom n2$. The simple process after $m$ steps is a
uniform labelled graph $G_{n,m}$ with $m$ edges. Define
\[
 H=\min\{m:V(G_{n,m})>r\},\qquad \mu=\mu_n(r)=\E H,\qquad
 P_m=\Pp(H\le m).
\]
Set $H=N+1$ if every prefix succeeds. Thus $H$ counts successful
prefixes including the empty graph. For $0<u<1$ put
$K(u)=\min\{m:P_m\ge u\}$. In the independent process $R_r$
counts fresh draws through the new failure, including that draw.

\begin{mainanswer}
Fix an integer $q\ge3$ and $0\le R<\infty$. Uniformly for integer
budgets $0\le r\le Rn$, the simple process satisfies
\[
 \Var H=\Theta(n),\qquad K(v)-K(u)=\Theta(\sqrt n)
                   \quad(0<u<v<1\text{ fixed}).
\]
In the independent process failure occurs almost surely for $n\ge2q$,
and
\[
 \sup_{n\ge2q}\ \max_{0\le r\le Rn}\E R_r<\infty.
\]
\end{mainanswer}

Taking $u=1/10$ and $v=9/10$ answers the width question for
the simple process. Theorem~\ref{thm:sampling} moves each fixed
interior quantile by $O(1)$ draws, giving the same answer with
replacement. The restart bound includes Liu's range $n\ge4q$.
It averages over the last successful graph and the fresh draws.
A particular feasible graph can last much longer.

\subsection{Extensions}
Knowing the width leaves the location and shape of the
transition open. A rare dense subgraph can force failure long
before the usual window. We shall see how the error budget
affects both the typical transition and these early failures.

Density means edges per vertex, half the average degree.

Write
\[
 z_m=(m-\mu)/\sqrt n,\qquad \Delta_m=P_{m+1}-P_m=\Pp(H=m+1).
\]
Unless specified otherwise $q\ge3$ is fixed, $0\le r\le Rn$ with
$R$ fixed, and estimates hold for all sufficiently large $n$.
Positive constants $b,B,C$ may depend on $q,R$ and may change
from line to line.

\subsubsection{Location and the cost of excess edges}
How far does the centre of the window move if we tolerate
errors? Let $s$ be the number of allowed errors per vertex. The threshold
$c_q(s)$ is the limiting number of edges per vertex at failure.

\begin{extension}[Location and onset, Section~\ref{rateproof}]\label{thm:location}
For $s\ge0$ there is a $c_q(s)>1/2$ such that $r/n\to s$ implies
$\mu_n(r)/n\to c_q(s)$. If in addition $m/n\to c$, then $P_m\to0$
for $c<c_q(s)$ and $P_m\to1$ for $c>c_q(s)$. For $0\le s\le t\le R$,
\begin{align}
 t-s&\le c_q(t)-c_q(s)\le B(\sqrt t-\sqrt s),\label{curve}\\
 \mu_n(\lfloor sn\rfloor)&\le n c_q(s)+B\sqrt n+1.\label{oneside}
\end{align}
Write $c_q=c_q(0)$. There are $a,b,B>0$ depending only on $q$ with
\begin{equation}\label{onset}
 \Pp\big(V(G_{n,m})\le r\big)\le B e^{-b\delta^2 n}
 \quad\text{if}\quad
 \begin{cases}
 0\le\delta\le1,\quad m\ge(c_q+\delta)n,\\
 0\le r\le a\delta^2 n .
 \end{cases}
\end{equation}
\end{extension}

Thus at $\delta n$ edges beyond $c_q n$, a typical graph needs at
least order $\delta^2 n$ deletions when $\delta\sqrt n\to\infty$.
The finite bound \eqref{oneside} controls the displacement of the
mean in one direction.

\subsubsection{The value of an extra error}
How many extra edges per vertex can we afford if we allow one more
error per vertex? A fixed balanced colouring makes an error on about
one edge in $q$ under uniform sampling. This suggests a gain of $q$,
but the best colouring can adapt to the graph. In particular an edge
with an endpoint of degree less than $q$ need never cost an error.
Define
\[
 \rho_q(d)=1-e^{-2d}\sum_{j=0}^{q-2}\frac{(2d)^j}{j!},
\]
the probability that a Poisson variable of mean $2d$ is at least $q-1$.

\begin{extension}[Gain from extra errors, Section~\ref{sec:slope}]\label{thm:slope}
Fix $q\ge3$. For $0\le s\le t\le R$,
\begin{equation}\label{eq:slope}
 q(t-s)\le \rho_q(c_q(R))^2\big(c_q(t)-c_q(s)\big).
\end{equation}
In particular $c_q(t)-c_q(s)>q(t-s)$ whenever $t>s$.
For $t\ge0$ and $z>0$,
\[
 (1-e^{-z})c_q(t)\le q(\log q+zt),\qquad
 \lim_{t\to\infty}\frac{c_q(t)}t=q .
\]
\end{extension}

Since $\rho_q(c_q(R))<1$, the gain per extra error exceeds $q$
uniformly over every bounded interval of budgets. No larger constant
works on the entire half-line. The upper estimate is a first-moment
bound. A stronger version follows from the annealed pressure bound
in \cite[Theorem~3.4]{CDGS}. The large-budget limit follows as well
from the finer large-degree estimates for the maximum $q$-cut
\cite{COMS,Sen}. The gain in \eqref{eq:slope} compares the thresholds
at arbitrary finite budgets.

\subsubsection{Uniform gains at large budgets}
At the threshold, $c_q(t)/t$ is the number of edges per allowed
error. A limit for that ratio alone says little about the gain from
a small change in budget. Thinning the edge set controls both scales.

\begin{extension}[Uniform slopes at large budgets, Section~\ref{sec:chord}]\label{thm:chord}
Fix $q\ge3$. For $0\le s<t$,
\[
 q<\frac{c_q(t)-c_q(s)}{t-s}\le\frac{c_q(t)}{t}.
\]
Consequently, for every $\varepsilon>0$ and all sufficiently large
$t$, every chord ending at $t$ has slope strictly between $q$ and
$q+\varepsilon$.
\end{extension}

In particular the gain per error approaches $q$ even if the change
in budget shrinks to zero. The upper comparison is the inverse form
of the thinning inequality of Kang and McDiarmid
\cite[proof of Corollary~14]{KM}.

\subsubsection{The probability of failing on a specified step}
A width of order $\sqrt n$ alone allows gaps where the probability
does not change. In fact every possible edge count in the central
window carries a comparable share of the probability.

\begin{extension}[Local probabilities, Section~\ref{locproof}]\label{window}
There is $\eta>0$ such that for $|m-\mu|\le\eta n$,
\begin{align}
 b e^{-B z_m^2}&\le \sqrt n\,\Delta_m\le B,\label{atom}\\
 b e^{-B z_m^2}&\le \min(P_m,1-P_m).\label{both}
\end{align}
In the same range, for $m\ge\mu$,
\begin{equation}\label{late}
  1-P_m+\sqrt n\,\Delta_m\le B e^{-b z_m^2}.
\end{equation}
\end{extension}

\subsubsection{Which edge counts give a prescribed probability?}
For example, moving the edge count by a fixed positive multiple of
$\sqrt n$ away from the median changes the probability by an amount
bounded away from zero.

\begin{extension}[Critical probabilities, Section~\ref{limits}]\label{location}
For any sequence $r=O(n)$,
\begin{align*}
 P_m\to0&\iff z_m\to-\infty,\\
 P_m\to1&\iff z_m\to+\infty,\\
 P_m\to u&\iff m=K(u)+o(\sqrt n)\qquad(0<u<1).
\end{align*}
For each sequence $r/n\to s$ and each $u\in[0,1]$ some sequence
$m/n\to c_q(s)$ has $P_m\to u$. At $r=\lfloor sn\rfloor$ and
$m=\lfloor n c_q(s)\rfloor$ we have $P_m\ge b$ uniformly for
$0\le s\le R$.
\end{extension}

\subsubsection{The chromatic number}
In 1960 Erd\H os and R\'enyi~\cite[Section~10, p.~59]{ER}
asked how
large the least number of colours $\chi(G_{n,m})$ is when
$m\sim cn$ and $c>1/2$. At a critical density, the limiting value
of $m/n$ alone cannot specify a typical number of colours. The
next result gives the alternatives and distinguishes them using
finite graph probabilities. Here $r=0$ and $\mu$ and $K(u)$ refer
to the palette of size $q\ge3$. Set $c_2=1/2$ for the lower
boundary of the range for three colours.

\begin{extension}[Chromatic number, Section~\ref{sec:chromatic}]\label{chromatic}
The limits $c_q$ exist, increase strictly and tend to infinity.
If $m/n\to c$ with $c_{q-1}<c<c_q$, then
$\Pp(\chi(G_{n,m})=q)\to1$. If $m/n\to c_q$, then
\[
 \Pp(\chi(G_{n,m})\in\{q,q+1\})\ \longrightarrow\ 1.
\]
At this density, with $\chi=\chi(G_{n,m})$,
\begin{align*}
 \Pp(\chi=q)\to1
   &\iff (m-\mu)/\sqrt n\to-\infty,\\
 \Pp(\chi=q+1)\to1
   &\iff (m-\mu)/\sqrt n\to+\infty,\\
 \Pp(\chi=q+1)\to u
   &\iff (m-K(u))/\sqrt n\to0\qquad(0<u<1).
\end{align*}
For every $u\in[0,1]$ some sequence $m\sim c_qn$ has limiting
probabilities $1-u,u$ for $q,q+1$, respectively. Moreover
\[
 \liminf_{n\to\infty}\Pp\big(\chi(G_{n,\lfloor c_q n\rfloor})=q+1\big)>0.
\]
\end{extension}

This does not determine the numerical values of $c_q$ or settle
convergence at the rounded count $\lfloor c_qn\rfloor$.

\subsubsection{A random shift of the whole process}
To see why the transition is smooth, orient each edge independently
by a fair coin. Let $X_m^s$ be the multiset of oriented edges through
time $m$ in the simple process, and write $\E_m^s U=\E U(X_m^s)$.
A statistic $U$ of such multisets \emph{ignores leaves} if adding an
edge whose first endpoint is isolated leaves $U$ unchanged. The cost
$V$ has this property. We can choose the colour of the new endpoint
last. An edge of this kind uses up a step without changing the cost.

\begin{extension}[A common shift, Section~\ref{sec:path}]\label{thm:path}
Fix positive integers $D,\Gamma$ and set $L=\Gamma n$. There is
$c>0$ such that for all sufficiently large $n$ and $n/D\le t\le L$
with $t$ integral, there exist an integer $cn\le b\le t$, a random
sequence of edge multisets $(Y_i)_{i\ge0}$ nondecreasing by inclusion,
and an independent
$J\sim\mathrm{Bin}(b,1/2)$ with the following property. For every
statistic $U$ ignoring leaves and every real test $\varphi$ of the
observed path with $|\varphi|\le1$,
\[
 \left|\E\varphi\big((U(X_m^s))_{t\le m\le L}\big)
       -\E\varphi\big((U(Y_{m-t+J}))_{t\le m\le L}\big)\right|
 \le e^{-cn}.
\]
\end{extension}

The same process $Y$ works for every choice of $U$. The shift
applies simultaneously to every observation in the interval.

\subsubsection{What one more edge changes}
Write $\nabla_h f(m)=f(m+h)-f(m)$ and $\nabla=\nabla_1$.
The first difference of $P_m$ is the probability of a crossing at
$m+1$. Its second difference measures how quickly this probability
can change from one edge count to the next.

\begin{extension}[Sharp bounds on differences, Section~\ref{sec:differences}]
\label{thm:differences}
Fix positive integers $D,\Gamma$. There is a constant $C>0$ such
that for all sufficiently large $n$, all $m,k\ge1$ satisfying
$n\le Dm$ and $m+k\le\Gamma n$, and every real statistic $U$
ignoring leaves with $|U|\le1$,
\[
 \left|\nabla^k f(m)\right|\le \bigl(C\sqrt{k/n}\bigr)^k,
 \qquad f(i)=\E_i^s U .
\]
This holds in particular for $f(i)=P_i$, uniformly over $q\ge3$
and $r\ge0$. For each fixed $q\ge3$, $R\ge0$ and integer $k\ge1$
there are $b,B>0$ such that for all large $n$ and $0\le r\le Rn$
some $m\ge1$ with $m+k\le\binom n2$ satisfies
\[
 |m-\mu|\le B\sqrt n,\qquad
 |\nabla^k P_m|\ge b\,n^{-k/2}.
\]
\end{extension}

\subsubsection{The shape of the transition}
Plot the failure probability against the number of edges from the
mean in units of $\sqrt n$. Any limiting curve determines the limits
of all its rescaled differences.

\begin{extension}[Local limits of the transition, Section~\ref{sec:profiles}]
\label{thm:profiles}
Fix $q\ge3$ and $R\ge0$. Take any sequence of sizes $n\to\infty$
and budgets $0\le r\le Rn$. Write
\[
 m_n(x)=\max\{0,\lfloor\mu+x\sqrt n\rfloor\},
 \qquad F_n(x)=P_{m_n(x)} .
\]
Some subsequence converges pointwise on $\R$. Along every
subsequence with pointwise limit $F$, the function $F$ is a
distribution function that extends to an entire function on $\mathbb C$.
For each integer $k\ge0$,
\[
 n^{k/2}\nabla^k P_{m_n(x)}\longrightarrow F^{(k)}(x)
 \quad\text{locally uniformly in }x .
\]
There are $b,B,C>0$, depending only on $q,R$, such that
\[
 \begin{aligned}
 |F^{(k)}(x)|&\le (C\sqrt k)^k &&(x\in\R,\ k\ge1),\\
 b e^{-B x^2}&\le F'(x) &&(x\in\R),\\
 F'(x)&\le B e^{-b x^2} &&(x\ge0).
 \end{aligned}
\]
\end{extension}

In particular $\sqrt n\,\Pp(H=m_n(x)+1)$ tends locally uniformly to
the strictly positive density $F'(x)$ along the same subsequence.
The theorem does not establish that all subsequences have the same limit.

\subsubsection{One random delay for all the crossing times}

Follow the same random ordering of the edges as we vary both the palette and
the number of monochromatic edges allowed. Write $H_{q,r}$ for the first
index at which every $q$-colouring has more than $r$ monochromatic edges,
with value $\binom n2+1$ if no such index exists. Fix integers
$3\le p\le Q$ and $R\ge0$, and set
$I_n=\{p,\ldots,Q\}\times\{0,\ldots,Rn\}$. Write
\[
   H=(H_i)_{i\in I_n},\qquad D(H)=(H_i-H_k)_{i,k\in I_n}.
\]
Revealing every signed difference fixes the relative order and spacing of
the crossings. How much randomness remains in their common location?
The accuracy of the answer depends on the smallest palette through
\[
   a(p)=\binom{p+1}2-(p+1)=\frac{(p+1)(p-2)}2 .
\]

\begin{extension}[Joint translation, Section~\ref{sec:joint}]\label{thm:joint-shift}
There are constants $c,C>0$ depending only on $p,Q,R$ such that for every
sufficiently large $n$ there exist an integer $b\ge cn$, a random vector
$Z\in\mathbb Z_{\ge0}^{I_n}$ and an independent $J\sim\mathrm{Bin}(b,1/2)$
satisfying
\[
  \left|\E f(H)-\E f(Z+J\mathbf 1)\right|\le C n^{-a(p)}
\]
for every real function $f$ with $|f|\le1$. Moreover, for each $i\in I_n$
and every real function $g$ with $|g|\le1$,
\[
  \left|\mathbb E\big[(-1)^{H_i}g(D(H))\big]\right|\le C n^{-a(p)} .
\]
\end{extension}

The same binomial variable moves every coordinate. Even a rule that sees every
signed difference can predict the parity of a specified crossing time with
success probability at most $1/2+(C/2)n^{-a(p)}$.

Could a different independent delay reduce this error?
A small clique forces a crossing before a long delay can
usually elapse.

\begin{extension}[Obstruction to translation, Section~\ref{sec:obstruction}]\label{thm:shift-obstruction}
For every $\lambda>0$ there are an integer $d\ge1$ and a constant $\eta>0$
such that, for all sufficiently large $n$, all integers $b\ge\lambda n$ and
all $z\in\mathbb Z_{\ge0}^{I_n}$, a variable $J\sim\mathrm{Bin}(b,1/2)$
satisfies
\[
  \Pp\{H_{p,0}\le\lfloor n/d\rfloor\}
   -\Pp\{z_{p,0}+J\le\lfloor n/d\rfloor\}\ge\eta n^{-a(p)} .
\]
\end{extension}

Averaging over any independent nonnegative random vector $Z$ preserves
this inequality. Thus the error order for bounded tests of the joint law is
sharp. An early copy of $K_{p+1}$ prevents proper $p$-colouring long
before the binomial delay usually expires.

\subsubsection{When is the early tail Gaussian in order?}
Late failure always has a Gaussian upper bound on a linear interval.
Early failure can have a much larger probability. For example, a
complete graph on $q+1$ prescribed vertices precludes a proper
$q$-colouring. At any fixed positive density the probability of
seeing this graph is only polynomially small.

\begin{extension}[Early tail criterion, Section~\ref{sec:early}]\label{thm:early}
Fix $q\ge3$, $R<\infty$. For all large $n$, $0\le r\le Rn$ and
$m\le\mu$,
\begin{equation}\label{eq:early-cost}
 P_m\le B e^{-b x^2/n},\qquad
 x=\min\{r,(\mu-m)\sqrt{r/n}\}.
\end{equation}
There is an integer $C>0$ depending only on $q$ such that
\begin{equation}\label{eq:early-obstruction}
 P_m\ge ((r+1)/n)^{C(r+1)}
 \quad\text{if}\quad C(r+1)\le\min(m,n),\quad m\le\binom n2 .
\end{equation}
For every $\alpha>0$, uniformly in $\alpha n\le r\le Rn$ and
$m\le\mu$,
\begin{equation}\label{eq:early-positive}
 P_m+\sqrt n\,\Delta_m\le B_\alpha e^{-b_\alpha z_m^2}.
\end{equation}
For any sequence $r=O(n)$, there are $b,B,\delta>0$ with
$P_m\le B e^{-b z_m^2}$ throughout $\mu-\delta n\le m\le\mu$ for
all large $n$ if and only if $\liminf r/n>0$.
\end{extension}

\subsubsection{What causes failure in a very sparse graph?}
Far before the usual transition, a graph can fail because a few of its
vertices carry unusually many edges. For three colours, disjoint copies of
$K_4$ give a second mechanism. Each copy forces one monochromatic edge.
The competition between these mechanisms can be quantified.

\begin{extension}[Early failure at small densities, Section~\ref{sec:deviation}]
\label{thm:deviation}
Fix $q\ge3$, put $u=r+1$, and set
\[
 A_q(n,u)=
 \begin{cases}
  \max\{(u/n)^3,\,1/(n^2 u)\},& q=3,\\
  (u/n)^q,& q\ge4 .
 \end{cases}
\]
For all sufficiently large $n$, $1\le u\le n$ and $m\le n/8$,
\begin{equation}\label{eq:costupper}
 P_m\le (C_q A_q(n,u))^u .
\end{equation}
Fix $a,\varepsilon>0$. For $an\le m\le\binom n2$ and large $n$, there are
$c,\delta>0$ and $U$ depending only on $a,\varepsilon,q$ such that
\begin{align}
 P_m &\ge (c (u/n)^{q+\varepsilon})^u &&(U\le u\le\delta n),\label{eq:costdense}\\
 P_m &\ge (c/(n^2 u))^u &&(q=3,\ 1\le u\le\delta n).\label{eq:costcliques}
\end{align}
In particular, for $an\le m\le n/8$ and $1\le u=o(n)$, assuming
$u\to\infty$ if $q\ge4$,
\begin{equation}\label{eq:rate}
 -\log P_m \sim
 \begin{cases}
 u\min\{3\log(n/u),\,\log(n^2 u)\},&q=3,\\
 qu\log(n/u),&q\ge4 .
 \end{cases}
\end{equation}
\end{extension}

For $q=3$ the two expressions agree when $u=n^{1/4}$. Below that
scale the four-clique construction attains the logarithmic rate.
Above it a single dense set does. The estimate concerns probabilities
and leaves the conditional structure of a failing graph open.

\subsubsection{Which small graphs account for failure?}
Theorem~\ref{thm:deviation} concerns logarithms. When the budget
is fixed we can determine the leading constant and describe the
obstruction inside a typical failing graph.

Fix $q\ge3$ and $u=r+1\ge1$. Call a finite simple graph a
\emph{witness} if its minimum degree is at least $q$ and every
$q$-colouring makes at least $u$ errors. The \emph{excess} is
the number of edges minus the number of vertices. Let $A=A(q,u)$
be the smallest excess of a witness. By the degree sum, a witness
of excess $a$ has at most $2a$ vertices. Thus $A$ can be found
by a finite search in order of increasing excess.

For $0\le k\le2A$ let $W_k$ count words of $k+A$ oriented edges
on $k$ labels, using every label, with distinct unordered pairs,
whose graph is a witness. Each labelled graph contributes
$2^{k+A}(k+A)!$ words. Define
\[
 L_{q,u}(d)=\sum_{k=0}^{2A}\frac{W_k\,d^{k+A}}{k!\,(k+A)!}.
\]
For example, at $q=3$, $u=1$ the only minimum-excess witness
is the complete graph on four vertices, giving
$L_{3,1}(d)=(2d)^6/24$.

The $q$-core is the largest induced subgraph of minimum degree
at least $q$, possibly empty. Removing vertices of smaller degree
one by one produces it. Each removed vertex can be coloured on
its return without adding an error.

\begin{extension}[Fixed budgets, Section~\ref{sec:fixed}]\label{thm:fixed}
The minimum $A$ exists and $L_{q,u}(d)>0$ for $d>0$.
Uniformly for $0\le m\le n/8$,
\begin{equation}\label{eq:leading}
 P_m=n^{-A}L_{q,u}(m/n)+O_{q,u}(n^{-A-1}).
\end{equation}
The probability of failure with a $q$-core of excess different
from $A$ is $O_{q,u}(n^{-A-1})$.
\end{extension}

\begin{extension}[Core on failure, Section~\ref{sec:fixedcore}]\label{thm:fixedcore}
Fix $d_0>0$. Uniformly for $d_0n\le m\le n/8$, conditional on failure,
the $q$-core has excess $A$ with probability $1-O_{q,u,d_0}(1/n)$.
If $u=1$ or $q=3$, then
\[
 A=u\,\frac{(q+1)(q-2)}{2}.
\]
In these cases every failing simple graph whose $q$-core has excess
$A$ has a core consisting of $u$ disjoint copies of $K_{q+1}$,
and for all real $d$ the leading polynomial is
\begin{equation}\label{eq:clique-coefficient}
 L_{q,u}(d)=\frac1{u!}
   \left(\frac{(2d)^{\binom{q+1}2}}{(q+1)!}\right)^u .
\end{equation}
\end{extension}

In particular a fixed budget for three colours leads to disjoint
four-cliques with conditional probability tending to one. Edges
outside the core may meet these cliques.

\subsubsection{What changes when repetitions are allowed?}
Write $\widehat P_m,\widehat\mu,\widehat K(u)$ for the distribution
function, mean and quantiles of the first failure under independent
draws with replacement. For integers $0\le k\le N$ and $d\ge0$ let $S_{k,d}$ be
the probability of staying within budget after a simple prefix of
length $k$ followed by $d$ independent draws from all $N$ pairs.
All occurrences count towards the cost.

\begin{extension}[Sampling comparison, Section~\ref{sec:sampling}]\label{thm:sampling}
Fix a positive integer $\Gamma$. For all $q\ge3$, $r\ge0$ and
$k+d\le\Gamma n$,
\[
 |S_{k,d}-(1-P_{k+d})|\le C_\Gamma/\sqrt n .
\]
For fixed $q\ge3$ and $r\le Rn$,
\[
 \sup_{m\ge0}|P_m-\widehat P_m|\le C/\sqrt n,\quad
 \sum_{m\ge0}|P_m-\widehat P_m|\le C,\quad
 |\widehat K(u)-K(u)|\le C_u\quad(0<u<1\text{ fixed}).
\]
\end{extension}

In particular the independent model has the same square-root
window. For sublinear budgets, the shift in the mean converges to
a positive constant.

\begin{extension}[Mean displacement, Section~\ref{sec:samplemean}]\label{thm:samplemean}
For $r\le Rn$,
\[
 -C\big(n^{-1}+\sqrt{r/n}\big)
 \le\widehat\mu-\mu-(\mu/n)^2\le C/n.
\]
Consequently $\widehat\mu-\mu\to c_q^2$ whenever $r=o(n)$.
\end{extension}

At zero budget a repeated edge cannot change feasibility.
Can we identify its effect on the probability at each step
inside the window?

\begin{extension}[Correction for proper colourings, Section~\ref{sec:correction}]
\label{thm:correction}
Let $r=0$ and fix a positive integer $\Gamma$. For $m+1\le\Gamma n$,
\[
 0\le P_{m+1}-\widehat P_{m+1}
 =\frac{\binom{m+1}2}{N}\Delta_m+O_{q,\Gamma}(n^{-1}).
\]
\end{extension}

The coefficient is the expected number of pairs of identical
draws. The order $n^{-1/2}$ in Theorem~\ref{thm:sampling}
is sharp throughout $|m-\mu|\le B\sqrt n$ for each fixed $B>0$
when $r=0$.

\subsection{Prior work}

Achlioptas and Friedgut~\cite{AF} proved sharpness around
a sequence of densities. Achlioptas and Naor~\cite[Theorem~1]{AN}
identified consecutive candidates for the chromatic number.
Coja-Oghlan and Vilenchik~\cite[Theorem~1.2]{CV} obtained a
single value for most average degrees. Preprints of Aronow and
Lopatto~\cite[Theorems~1.1 and~1.2]{AL} and
Carenini~\cite[Theorems~1.2 and~1.3]{C} address the limiting
location for fixed palettes. Chan~\cite[Section~1, (4) and (5)]{TC}
proposes an exact location for sufficiently large fixed palettes.

Perkins~\cite[Section~4.5]{Perkins} and Mizgerd, Perkins and
Wang~\cite{MPW} discuss the gap between sharpness and optimal
width. Wilson~\cite[Corollary~6]{W} used irrelevant edges
for the lower bound. For independent pairs, Aronow and Lopatto
obtained an upper bound of order $n/(\log n)^{3/2}$ at fixed
confidence. Carenini's estimates~\cite[(3.6) and (5.6)]{C}
allow any fixed logarithmic power~\cite[Section~1.2]{L}.
Liu~\cite[Theorem~1.2]{L} obtained $O(n^{2/3})$. Liu's reductions
\cite[Sections~2.3, 6.2, 6.3 and~8]{L} connect the restart and
variance problems to the second moment in~\cite[(2.2)]{L}.
We bound this moment at every budget.

Bayati, Gamarnik and Tetali~\cite{BGT} proved convergence of
the normalised maximum $q$-cut at fixed density. Kang and
McDiarmid~\cite[Proposition~13 and Corollary~14]{KM} used the
limiting deletion cost and thinning to describe positive-budget
thresholds. Their average-degree threshold $b_q(2s)$ equals
$2c_q(s)$ for $s>0$. Liu~\cite[Theorems~1.2 and~A.1]{L}
related positive cost to the proper colouring threshold and
gave a cubic lower bound for the cost and a fourth-power
exponent for success. Equation~\eqref{onset} gives quadratic
bounds for both.

\subsection{Proof strategy}

At cost $r$ a new edge causes failure exactly when its endpoints
agree in every optimal colouring. A vertex with such a partner
is \emph{active}. Long periods with many active vertices make
the failure time sensitive to a single edge. We bound the sum
of the active fractions even when later graphs receive larger
weights.

Delete the edges at a random vertex. If the vertex was active,
forcing all its neighbours to share a colour is too expensive.
Identifying them produces a smaller test but distorts the edge
law and the weight. A factorial bound in the degree controls
the first effect. For the second, erase the incidences on which
the test depends. The total increase of the weight up to failure
pays for the losses.

An exponential weight gives a second moment estimate. Testing one
edge at different times then controls both the restart mean and
the variance of the failure time. The variance bounds the width
from above. For the reverse inequality, a leaf never changes the
optimum. Counting possible leaf insertions limits each jump in
failure probability. Randomising the positions of many leaves
together gives a common delay for the entire transition.

\section{Proof of the main theorem}\label{sec:main}

We need to control the time spent with many active vertices.
A test for activity depends on the same graph that determines
how long the process has survived. The weight in the following
estimate lets us retain information about the past while
testing for activity at a later time.

\subsection{Occupation at the crossing}\label{weights}

The use of lifetimes and omitted constraints builds on methods
for random satisfiability~\cite[Section~1.3]{AL},
\cite[Section~1.1.2]{C}, \cite{CSAT}. Aronow and Lopatto
\cite[Lemmas~5.3, 6.8 and~6.9]{AL} and
Carenini~\cite[Sections~4 and~5]{C} use common neighbours to
control class growth and identify vertices for proper colourings.
Carenini uses degree weights. Liu~\cite[Sections~4 and~5]{L}
tracks agreement in all minimum-cost colourings at successive
cost levels. We allow arbitrary increasing weights, including
averages over past arrival orders.

Use independent uniform ordered pairs of distinct vertices, with
replacement, on a fixed set of $n\ge2$ vertices. Let $X_m$ be the
multiset of the first $m$ draws. The order of the endpoints has no
effect on $V$. A pair is \emph{fatal} at $x$ if inserting it raises
$V$. Since the rise is at most one, this means that its endpoints
have the same colour in every minimiser on $x$. Thus the fatal pairs
are the pairs of distinct vertices in common classes of an equivalence
relation. Write $S_u(x)$ for the class of $u$. A vertex $u$ is active
if $|S_u(x)|>1$. Write $f(x)$ for the fraction active and put
\[
 a_r(x)=\one_{\{V(x)=r\}} f(x),\qquad
 F_r(x)=a_r(x)+\one_{\{V(x)>r\}}.
\]
The function $F_r$ increases under insertion. Indeed, as long as
the optimum is unchanged, minimisers can only be lost. For a horizon
$L$ let
\[
 A_{r,L}=\sum_{m=0}^L a_r(X_m),\qquad
 H_{r,L}=\sum_{m=0}^L\one_{\{V(X_m)\le r\}},\qquad
 \tau=H_{r,L}-1 .
\]
The latter two indices record the capped crossing and its last
successful prefix. The empty prefix is included.

\begin{proposition}[Increasing weights and occupation]\label{occupation}
For each integer $\Gamma\ge1$ there are $K,\lambda,B>0$ such that
for all $q\ge3$, $n\ge2$, $r\ge0$, $L\le\Gamma n$ and every
nonnegative function $W$ of the multiset, increasing under insertion,
\begin{equation}\label{weighted}
 \E\sum_{m=0}^L a_r(X_m)W(X_m)\le K\,\E W(X_\tau).
\end{equation}
In particular, in the independent process,
\begin{align}
 \E e^{\lambda A_{r,L}}&\le2,\qquad
 \Var H_{r,L}\le B L,\label{emom}\\
 \E\exp\{t(H_{r,L}-\E H_{r,L})\}&\le\exp(BLt^2)
                \qquad(0\le t\le1).\label{mgf}
\end{align}
For fixed $q,R$, $n\ge2q$ and $r\le Rn$ the occupation has a
uniformly bounded exponential moment at some positive parameter for
every horizon, both with and without replacement. In the simple
process horizons run up to $\binom n2$.
\end{proposition}

For example, \eqref{weighted} applies to the indicator of any
increasing event. A bound on $\E A_{r,L}$ alone gives no proportional
control of occupation restricted to that event. In Sections~\ref{moments}
and~\ref{entropy} we use two further choices of $W$ to treat the
exponential moments of occupation and of the crossing time. The
distinction is important. The delay created by a single edge can be
large, even when its contribution to the active fraction is small.

\subsubsection{A finite marking calculation}
Fix $L$, write $d=2/n$, $A=2\Gamma+1$ and
$T_j(y)=y^j/j!$. Thus $(L+1)d\le A$. For a multiset function $g$ write
\[
 \Lop g=\sum_{m=0}^L \E g(X_m),\qquad
 \Lop^-g=\sum_{m=0}^{L-1}\E g(X_m).
\]
For $x$ a multiset, $x+e$ inserts one occurrence and $x-e$ erases
one specified occurrence. Unless indicated otherwise, $e$ under
$\E_e$ is a fresh uniform pair. For $D\ge0$, exchangeability gives
\begin{equation}\label{mark}
 \Lop\sum_{e\in x}D(x-e,e)
   =\sum_{m=0}^{L-1}(m+1)\E D(X_m,e)
   \le L\Lop^- \E_e D(x,e).
\end{equation}
Every occurrence contributes separately.

Designate a fixed set of pairs as exceptional. Let $\rho$ be its
probability, $J$ the number in $x$, $x^\circ$ the remaining multiset
and $x^\bullet$ the exceptional part. If $Y_j$ consists of $j$
independent exceptional draws, then for $D\ge0$,
\begin{equation}\label{markall}
 \Lop\big[\one_{\{J=j\}}D(x^\circ,x^\bullet)\big]
 \le T_j((L+1)\rho)\,\Lop\E_{Y_j}D(x,Y_j).
\end{equation}
At length $m$ mark the $j$ positions in $\binom mj$ ways and
drop the restriction that the others avoid the exceptional set.
The argument applies equally to $\Lop^-$, with the same coefficient.
When $\rho=0$ only $j=0$ is needed.

Suppose $g\ge0$ vanishes at $J=0$. A useful consequence is
\begin{equation}\label{positive}
 \Lop g\le e^{(L+1)\rho}
   \Lop\sum_{e\in x^\bullet}(g(x)-g(x-e))_+ .
\end{equation}
Indeed let $a_j$ be the part of $\Lop g$ at $J=j$, and $b_j$ the
corresponding part of the sum of positive losses. By \eqref{mark},
$j a_j\le b_j+(L+1)\rho\,a_{j-1}$. On iteration the coefficient
of $b_i$ in $a_j$ is bounded by
$((L+1)\rho)^{j-i}(i-1)!/j!$ for $1\le i\le j$.
Summing gives \eqref{positive}.

\subsubsection{What a deletion costs}
In proving \eqref{weighted}, denote the specified budget by $r_*$.
Use
\begin{align*}
 Q&=\E W(X_\tau)= W(0)+\Lop^-\E_e
  \one_{\{V(x+e)\le r_*\}}\big(W(x+e)-W(x)\big),\\
 M&=\max_{0\le r\le r_*}\Lop(a_r W).
\end{align*}
The expression for $Q$ follows by telescoping on the successful
prefixes. At every $r\le r_*$ we have
\begin{equation}\label{base}
 \Lop\big[\one_{\{V(x)\le r\}}W(x)\big]\le (L+1)Q .
\end{equation}
Throughout the argument the vertex set stays fixed, including the
isolated vertices left by erasures.

Write $x-U$ for deletion of every edge meeting $U$, and $x-u$ for
$x-\{u\}$. Put
\[
 D_U(x)=\one_{\{V(x)\le r\}}\big(W(x)-W(x-U)\big).
\]
If $|U|\le j$, exceptional edges meeting $U$ have probability at
most $jd$. For such $e$ the positive loss in $D_U$ on erasing $e$
is bounded by
$\one_{\{V(x)\le r\}}(W(x)-W(x-e))$. Consequently, for a random
$U$ independent of $x$, of size at most $j$, with
$\Pp(e\text{ meets }U)\le\theta$ for every fixed $e$,
\begin{equation}\label{erase}
 \E_U\Lop D_U\le e^{jA}(L+1)\theta\,\big(Q-W(0)\big).
\end{equation}
This is \eqref{positive} followed by \eqref{mark}, averaging the
marked edge's incidence with $U$ before using the expression for $Q$.

In particular, erasing a uniform root $u$ costs at most
$e^A A(Q-W(0))$. We shall then erase the set $U$ of its neighbours
from $y=x-u$. To estimate $\Lop D_U(y)$ for fixed $u$, mark the
entire star of $u$ by \eqref{markall}. At star size $j$ the
neighbours are the distinct labels in $j$ independent uniform
choices off $u$. Each edge meets them with probability at most
$2j/(n-1)\le 2jd$. Thus the second erasure costs at most
\begin{equation}\label{erase2}
 \sum_{j\ge0} T_j(A)e^{jA}2jA\,\big(Q-W(0)\big)
 \le 2A\exp(Ae^{A+1})\big(Q-W(0)\big).
\end{equation}
Here we used $j\le e^j$. In particular the dependence of the original
neighbours on the graph has disappeared before \eqref{erase} is applied.

\subsection{A degree estimate with an erased star}\label{degree}

Let $u$ be uniform on the vertices, independently of the graph.
Write $J_u(x)$ for the degree of $u$ counting multiplicity and put
\[
 p_r(x,u)=\one_{\{V(x)=r\}}\frac{|S_u(x)|-1}{n-1},
 \qquad W_u(x)=W(x-u).
\]
Thus $p_r$ is the probability of crossing the budget on a uniform
edge incident to $u$, with value zero if the budget is already
exceeded. Define
\[
 B_j(r)=\E_u\Lop\big[\one_{\{J_u=j\}}W_u p_r\big].
\]
The central point is to obtain factorial decay in $j$ with an error
that can be absorbed into $M$. The erased weight $W_u$ is unchanged
by any insertion at $u$.

\subsubsection{Incident insertion and ordinary insertion}
For $0<\eps\le1$ let $h=(p_r-\eps)_+$ and $b_\eps=\log(1+1/\eps)$.
For a fixed root define a potential
\[
 P(x)=\log\left(1+\frac{\sigma(x)}{\eps n}\right),\qquad
 \sigma(x)=
 \begin{cases}
 0& V(x)<r,\\
 |S_u(x)|& V(x)=r,\\
 n& V(x)>r .
 \end{cases}
\]
It increases from a nonnegative value up to at most $b_\eps$.
Write $\partial P(x)=\E_e[P(x+e)-P(x)]$. If $e_u$ is instead
conditioned to be incident to $u$, then
\begin{equation}\label{inc}
 \E_{e_u}h(x+e_u,u)\le p_r(x,u)+p_{r^-}(x,u)+20\partial P(x)
\end{equation}
where $r^-=\max(r-1,0)$. From below level $r$ the only possible
contribution is a fatal edge at level $r-1$ if $r\ge1$. Above $r$
the left side is zero.

Here are the details at level $r$. Write $S=S_u(x)$, $s=|S|$.
On the complement of $S$ join $i$ and $k$ if in every minimiser
at least one has the colour of $u$. Extend this symmetric relation
to all vertices by giving those in $S$ empty neighbourhoods.
Let $R_i$ be the neighbourhood of $i$, $d_i=|R_i|$ and
$d_{ik}=|R_i\cap R_k|$. Inserting $ui$ without changing the optimum
retains precisely the minimisers in which $i$ differs from $u$.
Hence the class of $u$ grows by $d_i$. The same conclusion holds
with any vertex of $S$ in place of $u$. Inserting $ik$, if it
preserves the optimum, forces every vertex of $R_i\cap R_k$ into
the class. Indeed a minimiser in which such a vertex differs from
$u$ would have to give both $i$ and $k$ the colour of $u$.

Put $w(t)=(\eps n+s+t)^{-1}$ and $g(t)=tw(t)$. A gain of at least
$t$ in $\sigma$ raises $P$ by at least $g(t)$, by integration.
If the budget is exceeded the same lower bound holds for any
$t\le n-s$. With $D=\sum_e(P(x+e)-P(x))$ over ordered pairs, we
therefore have
\[
 s\sum_i g(d_i)\le D,\qquad \sum_{i\ne k}g(d_{ik})\le D.
\]
We use the weighted common-neighbour estimate
\begin{equation}\label{wedge}
 \sum_i d_i^2 w(d_i)\le2\sum_{i,k} d_{ik} w(d_{ik}).
\end{equation}
To see it, charge the two ends of a relation edge $ij$ to the end
$i$ of larger degree, breaking ties arbitrarily. Its total charge
$g(d_i)+g(d_j)$ is at most $2g(d_i)$, hence at most
$2\sum_{k\in R_i}w(d_{jk})$, since $d_{jk}\le d_i$. Summing and
allowing both orientations gives \eqref{wedge}, including the diagonal.
Its diagonal sum before the factor two is $\sum_i g(d_i)\le D$.

If $h(x+ui,u)>0$ then $s+d_i\ge\eps n$. Thus, whether or not
$ui$ is fatal,
\[
 h(x+ui,u)\le p_r(x,u)+
        \frac{2(s+d_i)g(d_i)}{n-1}.
\]
Indeed when the left side is positive the extra numerator $d_i$
is at most $2(s+d_i)g(d_i)$. The sum of these upper numerators
over $i$ is at most $2(D+4D)=10D$. Dividing by $(n-1)^2$ gives
\eqref{inc}, since $D=n(n-1)\partial P$.

\subsubsection{Accumulated drift}
For fixed $u$,
\begin{equation}\label{drift}
 \Lop^-\big[\one_{\{J_u=j\}}W_u\,\partial P\big]
       \le (j+1)T_j(A)b_\eps Q.
\end{equation}
Telescope the nonnegative quantity
$\one_{\{J_u=j\}}W_u(b_\eps-P)$. While $J_u=j$, subtracting
its next value from its current value pays for the increment
$W_u(P(x+e)-P(x))$, except for an increase of $W_u$. If $e$
misses $u$, the error is at most
\[
 b_\eps\one_{\{V((x-u)+e)\le r\}}
        \big(W((x-u)+e)-W(x-u)\big).
\]
Indeed the new potential is $b_\eps$ whenever the erased graph
exceeds budget. If $e$ meets $u$, the next value of the telescoping
quantity is zero. The total error from the first case, restricted to
$J_u=j$, is at most $b_\eps T_j(A)(Q-W(0))$ by \eqref{markall}.
The initial value is at most $b_\eps W(0)$ for $j=0$ and zero otherwise.

It remains to pay for entrance to $J_u=j$ from $j-1$ when $j\ge1$.
The entering value is at most $b_\eps W(x-u)$ on the event
$V(x-u)\le r$ and zero otherwise. The entering edge meets $u$ with
probability $d$. By \eqref{markall} and \eqref{base}, the integrated
entrance cost is at most
$d b_\eps T_{j-1}(A)(L+1)Q\le jT_j(A)b_\eps Q$.
This proves \eqref{drift}.

\subsubsection{Factorial decay}
For $0<\delta\le1$ put
\[
 D_\delta=\delta M+(1+b_\delta)Q.
\]
We claim that for all $0\le r\le r_*$,
\begin{equation}\label{factorial}
 B_j(r)\le T_j(23A)D_\delta .
\end{equation}
At $j=0$ the root can take any colour in an optimum, so
$B_0(r)=0$. At degree $j+1$ replace $p_r$ by $h$. The error
averaged over $u$ is at most $\eps M$, since $p_r>0$ requires
an active root at level $r$ and $W_u\le W$. Mark one of the
$j+1$ incident occurrences by \eqref{mark}, apply \eqref{inc}
to the remaining graph and then \eqref{drift}. This gives
\begin{align*}
 (j+1)B_{j+1}(r)
 &\le (j+1)\eps M+A\big(B_j(r)+B_j(r^-)\big)\\
 &\hspace{12mm}+20 A(j+1)T_j(A)b_\eps Q .
\end{align*}
Here $W_u$ takes exactly the same value after removal of the mark.
Choose $\eps=\delta/(j+1)!$. Then
\[
 (j+1)b_\eps\le (j+1)\big(b_\delta+(j+1)^2\big)
         \le 8^j(1+b_\delta),
\]
since $j+1\le 2^j$. The terms on the right in the recurrence are
bounded in succession by $1,2A,20A$ times $T_j(23A)D_\delta$,
using induction simultaneously in the budgets. Since $A\ge1$,
this proves \eqref{factorial}.

\subsection{Identifying the neighbours}\label{merge}

Suppose $V(x)=r$ and $u$ is active. Let $y=x-u$ and let $U$ be the
distinct neighbours of $u$ in $x$. There cannot be a colouring of $y$
of cost at most $r$ giving one colour to $U$. Otherwise the root could
take at least two colours while satisfying the entire star, since
$q\ge3$. Each choice gives an optimum on $x$. This contradicts
agreement of $u$ with some fixed other vertex in every optimum.

Identify the vertices in $U$ with the unused vertex $u$ in $y$.
Call the quotient test successful when there is no edge inside $U$
and the resulting multiset has cost at most $r$. Counting an internal
edge as a failure only enlarges the event to be estimated. For a fixed
$u$ and $U$ avoiding $u$, put
\[
 g_U(y)=W(y-U)\one_{\{J_u(y)=0,\ V(y-U)\le r,\
                        \text{quotient test fails}\}} .
\]
At an active root at level $r$ the weight $W(x)$ is the sum of
$D_{\{u\}}(x)$, $D_U(y)$ and $g_U(y)$. These are nonnegative on all
inputs. The erasure bounds of Section~\ref{weights} control the first
two terms. For the last term mark all $j$ root edges by
\eqref{markall}. This supplies the factor $T_j(A)$ and leaves $U$
of size at most $j$, independent of the new input $y$.

Fix such $U$. The function $g_U$ vanishes if there is no incidence
with $U$. Use \eqref{positive} with exceptional edges meeting $U$.
A positive loss on deleting $e$ requires that $y-e$ avoid $u$,
have no internal edge of $U$, and pass the quotient test. Indeed
the weight on the erased graph and its feasibility are unchanged.
Let $z$ be the image of $y-e$ under the identification. Then
$z-u=y-U$. Either $e$ is internal to $U$, or its image is incident to
$u$ and crosses the budget from $z$. As $e$ is a marked uniform pair,
the first case costs at most $d^2j^2$. The second costs at most
$d(j+1)p_r(z,u)$, since every given image edge at $u$ has at most
$j+1$ preimages. In both statements the costs are upper bounds on
the probability over $e$ for fixed $y-e$.

At fixed length the measure of the remaining words, restricted to
those avoiding $u$ and having no internal edges of $U$, pushes
forward to at most $(j+1)^{J_u(z)}$ times ordinary word measure.
In fact each image edge off $u$ has at most one preimage, and the
multiplicities multiply along a word. Thus \eqref{mark} and
\eqref{positive}, with $W_u(z)=W(z-u)$, give
\begin{align}
 \Lop g_U\le e^{jA}(L+1)\Lop\big[&(j+1)^{J_u}W_u
 \big(d^2j^2\one_{\{V(z-u)\le r\}}\notag\\
 &\hspace{32mm}+d(j+1)p_r(z,u)\big)\big].\label{quot}
\end{align}
Here $\Lop$ on the right integrates $z$. This bound is independent of
the labels in $U$, so one can average the term involving $p_r$ over $u$.

For the first expectation on the right, \eqref{markall} applied to
the $i$ edges at $u$ and \eqref{base} give
\[
 \Lop\big[(j+1)^{J_u}W_u\one_{\{V(z-u)\le r\}}\big]
       \le e^{(j+1)A}(L+1)Q.
\]
For the second one, \eqref{factorial} gives
\[
 \E_u\Lop\big[(j+1)^{J_u}W_u p_r\big]
  = \sum_{i\ge0}(j+1)^i B_i(r)\le e^{23(j+1)A}D_\delta .
\]
After averaging, \eqref{quot} is therefore bounded by
\[
 e^{jA}A\left[j^2 A e^{(j+1)A} Q+
                (j+1)e^{23(j+1)A}D_\delta\right].
\]
Since $Q\le D_\delta$, multiplication by $T_j(A)$ and summation
over $j$ give a total of at most
\[
 A(A+1)e^{23A}\exp(Ae^{24A+2})D_\delta .
\]

This proves $M\le C D_\delta$, for instance with
\[
 C=1+Ae^A+2A\exp(Ae^{A+1})+
                  A(A+1)e^{23A}\exp(Ae^{24A+2}).
\]
Indeed the inequality holds before the maximum over $r$, adding
the costs of the two erasures. Taking $\delta=1/(2C)$ gives
$M\le2C(1+b_\delta)Q$ and proves \eqref{weighted}. The large
constant is immaterial. Its independence of the palette, budget
and increasing weight at a fixed linear horizon is useful.

\subsection{Occupation moments and the variance}\label{moments}

\subsubsection{Averaging over orders}
For a multiset $x$ take a uniform order of its occurrences, with
prefixes $x_i$, and let
\[
 W(x)=\E_{\rm ord}\exp\left(t\sum_{i=0}^{|x|} F_r(x_i)\right),
 \qquad t>0.
\]
This is increasing. Couple an order with its restriction upon
deleting one labelled occurrence. Each corresponding prefix can
only lose edges, and the extra summand is nonnegative. The last
occurrence in a uniform order is uniform. Thus for $|x|>0$
\[
 W(x)-\frac1{|x|}\sum_{e\in x}W(x-e)
       =(1-e^{-t F_r(x)})W(x).
\]
In particular at a successful prefix the right side is bounded
by $t a_r(x)W(x)$. Since $F_r(0)=0$, the expression for $Q$
in Section~\ref{weights} gives
\[
 \E W(X_\tau)\le1+t B_t,\qquad
 B_t=\E\sum_{m=0}^L a_r(X_m)W(X_m).
\]
Moreover $\E e^{tA_{r,L}}\le 1+t B_t$ by telescoping the exponential
of the prefix sums. In this calculation the increment vanishes after
failure, and at a successful prefix every earlier stage equals the
corresponding activity. Conditioning on the multiset of that
deterministic prefix therefore gives the required $W$. No uniformity
of the order conditional on a stopping event is required.
By \eqref{weighted}, $B_t\le K(1+t B_t)$. Choosing $t=1/(2K)$ gives
the first inequality of \eqref{emom}.

\subsubsection{A common test}
Let $c(x,e)$ be the indicator that $V(x)=r$ and $e$ is fatal there.
Both endpoints of such an edge are active. Therefore
\begin{equation}\label{test}
 \E_e c(x,e)\le a_r(x)^2,\qquad
 \E_e[c(x,e)c(y,e)]\le a_r(x)a_r(y).
\end{equation}
For the first inequality sample the endpoints without replacement.
For the second take the smaller of the two individual bounds.
The product of active fractions thus controls the cost of applying
one test at different times.

For an independent word of length $L$, delete the $i$th occurrence
and leave its slot empty, counting the prefix at the empty slot as
well. The resulting feasible count $H^{(-i)}$ is independent of
that occurrence conditional on the rest. It dominates $H_{r,L}$.
Their difference is at most $\sum_{j=0}^{L-1}c(X'_j,e_i)$ on the
shortened word $X'$ with the deleted edge $e_i$ as a common test.
The product variance inequality gives
\[
 \Var H_{r,L}\le\sum_{i=1}^L \E(H^{(-i)}-H_{r,L})^2
                   \le L\,\E A_{r,L-1}^2.
\]
For clarity, the first bound follows by revealing the coordinates
in order and summing the mean squares of the martingale differences.
In the $i$th difference subtract $H^{(-i)}$ in both conditional
expectations, then bound the conditional variance by its second
moment. The second bound uses \eqref{test}. Finally,
$\lambda^2\E A_{r,L-1}^2\le4$ by the exponential bound. This proves
\eqref{emom}, with $L=0$ immediate.

\subsection{A one-sided exponential estimate}\label{entropy}

Fix a horizon $L\le\Gamma n$ in the independent model. Write
$H'=H_{r,L}$, $a_i=a_r(X_i)$ and $Z(t)=\E e^{tH'}$. We first show
\begin{equation}\label{tri}
 T(t):=\E\sum_{0\le i\le j\le L}e^{ti}a_i a_j\le K^2 Z(t)
                   \qquad(t\ge0).
\end{equation}
Taking $W(x)=e^{t|x|}$ in \eqref{weighted} gives
$\E\sum_i e^{ti}a_i\le K Z(t)$. Next take
\[
 W(x)=\E_{\rm ord}\sum_{i=0}^{|x|} e^{ti} F_r(x_i).
\]
This is increasing by the same restriction coupling, and its
difference from its mean after a uniform deletion is
$e^{t|x|} F_r(x)$, for nonempty $x$. Since $W(0)=0$, summing the
increments along successful prefixes gives
$\E W(X_\tau)=\E\sum_i e^{ti}a_i$. For a deterministic $j$,
$\E[a_j W(X_j)]=\E\sum_{i\le j}e^{ti}a_i a_j$, since $a_j$
vanishes after failure. Apply \eqref{weighted} again to get \eqref{tri}.

Write $\phi(y,b)=y\log(y/b)-y+b$ for $y,b>0$. For a positive
random variable $Y$ on a finite product space set
$\Ent(Y)=\E\phi(Y,\E Y)$. If $Y_i>0$ depends on all coordinates
except $i$, independence gives
\begin{equation}\label{tensor}
 \Ent(Y)\le\sum_i\E\phi(Y,Y_i).
\end{equation}
Indeed, on revealing the coordinates in order the left side telescopes
into the entropies in each new coordinate of the averages over
unrevealed coordinates, averaged over the past. In each term
$\E\phi(U,b)$ is minimised at $b=\E U$. Compare with the average
of $Y_i$ over the unrevealed coordinates. Joint convexity of $\phi$
(by the perspective of $y\log y$) gives the corresponding term
on the right.

For $Y=e^{tH'}$ take $Y_i=e^{tH^{(-i)}}$. Let $h=H'$, $g=H^{(-i)}$
and $k=g-h$. Then
\[
 \phi(e^{th},e^{tg})=e^{th}(e^{tk}-1-tk)
 \le t^2\sum_{u=0}^{k-1}e^{t(h+u+1)}(k-u).
\]
To see this, integrate the second derivative of $e^{ts}$ from
$0$ to $k$ with factor $k-s$, and split into unit intervals.
The $k$ prefixes counted by $g$ but not by $h$ are precisely
$h,\ldots,g-1$ when $k>0$. They occur at or after slot $i$.
On the shortened word, prefix $h+u$ corresponds to length $h+u-1$,
where $c(X'_{h+u-1},e_i)=1$. Pair each such length with all the
remaining ones, including itself. Thus
\[
 \phi(Y,Y_i)\le t^2 e^{2t}\!
 \sum_{0\le j\le l<L}e^{tj}c(X'_j,e_i)c(X'_l,e_i).
\]
The common test \eqref{test}, \eqref{tensor} and \eqref{tri} imply
\[
 \Ent(e^{tH'})\le Lt^2 e^{2t} T(t)\le e^2K^2 L t^2 Z(t)
                  \qquad(0\le t\le1).
\]
Finally the derivative of $t^{-1}\log Z(t)$ for $t>0$ is
$\Ent(e^{tH'})/(t^2 Z(t))$. Integrate from zero, where the quotient
$t^{-1}\log Z(t)$ has limit $\E H'$. This proves \eqref{mgf}.

\subsection{Simple graphs and fresh continuations}\label{transfer}

Put $N=\binom n2$ and write $S_m$ for the event that the independent
word through $m$ contains no repeated unordered edge. Conditional
on $S_m$ it is a uniform simple process through $m$ with independent
orientations. At any fixed linear horizon we have
\begin{equation}\label{birth}
 \pi_m:=\Pp(S_m)=\prod_{i=0}^{m-1}(1-i/N)\ge e^{-8\Gamma^2}
      \qquad(m\le\min(N,\Gamma n)).
\end{equation}
Indeed the log of the reciprocal is at most
$N\int_0^{m/N}-\log(1-u)\,\rd u\le m^2/N$,
since $x+(1-x)\log(1-x)\le x^2$ on $[0,1]$ by $\log(1-x)\le-x$,
with the continuous value at $x=1$.

Take $R$ integral by rounding up, and put $\Gamma_0=4q(q+R+1)$.
For $n\ge2q$ any colouring makes at least a $1/(2q)$ fraction of
pairs monochromatic, by summing the squares of its class sizes.
The expectation of the exponential of minus its cost therefore
drops by a factor at most $e^{-1/(4q)}$ per independent draw.
Markov's inequality and a union bound give
\begin{equation}\label{survive}
 \Pp(V(X_m)\le r)\le q^n e^{r-m/(4q)}\le e^{-n}
   \qquad(r\le Rn,\ m\ge\Gamma_0 n).
\end{equation}
For $L=\Gamma_0 n\le N$, conditioning on $S_L$ gives the same
bound at $L$ up to the fixed factor $\pi_L^{-1}$.

Write $M_n(r)=\E H_{r,L}$ in the independent model. Conditioning
the second moment about $M_n(r)$ on $S_L$ and using \eqref{emom}
bounds it by $O(n)$ for the capped simple process. The full
simple count $H$ differs by at most $N$ and only on survival at $L$.
Thus uniformly for large $n$,
\begin{equation}\label{meancomp}
 |\mu_n(r)-M_n(r)|\le B\sqrt n,\qquad \Var H\le Bn.
\end{equation}
For any fixed $D>0$ we further have
\begin{equation}\label{upper}
 \Pp(H\ge\mu+z)\le B e^{-b z^2/n}\qquad(0\le z\le Dn).
\end{equation}
Indeed, by \eqref{mgf}, \eqref{meancomp} and \eqref{survive}, the
left side is at most
\[
 \pi_L^{-1}\{\exp(Bnt^2+B\sqrt n\,t-tz)+e^{-n}\}.
\]
Take $t=az/n$ with $a>0$ small in terms of $D,B$, using
$Bz/\sqrt n\le B^2+z^2/(4n)$. Bounded $n$ can be included by
enlarging the constants.

\subsubsection{Long horizons}
For $m\ge4\Gamma_0 n$ survival has probability at most
$e^{-m/(16q)}$ in either model, whenever the length is defined.
For the simple process keep for each colouring its exponential
weight only until its cost exceeds $r$, setting it to zero thereafter.
While the weight is positive, at least $N/(2q)-r\ge N/(4q)$
monochromatic pairs remain available, since $N\ge m\ge4qr$.
The conditional expected weight drops by a factor at most
$e^{-1/(8q)}$. Thus $q^n e^{r-m/(8q)}$ bounds survival, as required.
The independent case follows directly from the first bound
in \eqref{survive}.

Up to $4\Gamma_0 n$ the occupation moment follows from
\eqref{emom} and \eqref{birth}. At length $m$ the increment in
$e^{tA_{r,m}}$ is at most $e^{tm}$ times the survival indicator
at $m$, since the empty prefix has zero activity. Taking $t$ small
enough that $t\le1/(32q)$ gives a summable bound for the remaining
increments. This proves the assertion for arbitrary horizons and completes
Proposition~\ref{occupation}.

\subsubsection{Continuing after a discarded edge}
The independent process fails almost surely by \eqref{survive}.
Put $p(x)=\E_e c(x,e)$. Given $X_i$, the probability that the first failure
occurs at draw $i+1$ is $p(X_i)$. For a fresh continuation
from there, the chance of surviving at least $j$ more edges
is the conditional probability that $V(X_{i+j})\le r$, using the
original process through $i$ and independent draws thereafter.
Consequently the required mean, including the new failing edge, is
\[
 \sum_{i,j\ge0}\E\!\left[p(X_i)\one_{\{V(X_{i+j})\le r\}}\right]
 \le \E\Big(\sum_{i\ge0}a_r(X_i)\Big)^2.
\]
Indeed $p(X_i)\le a_r(X_i)^2$ and $a_r$ cannot decrease through a
successful extension. The right side is uniformly bounded by the
occupation moment, by monotone convergence. This proves the restart
assertion of the main theorem.

\subsection{Leaf insertion and the size of a jump}\label{transport}

Liu \cite[Appendix~A.5]{L} marks leaves and isolated vertices.
On compact intervals of positive densities the relative bound
\eqref{relative} for the failure probability follows already from
\cite[(A.7)]{L}. Indeed, applying the Lipschitz map $x\mapsto e^{-x^2/2}$
to the truncated square root of the negative log probability bounds
the change in the square root of the probability by $O(n^{-1/2})$.
The truncation costs exponentially little. Factor the difference
of the probabilities and apply this to the event and its complement.
Proposition~\ref{sense} controls arbitrary real statistics and
the Hellinger distance between entire laws.

Recall that $U$ ignores leaves if $U(x+e)=U(x)$ whenever the first
endpoint of $e$ is isolated in $x$. Write $\E_m^s,\Var_m^s$ for
expectation and variance in the simple model with $m$ edges and
independent uniform orientations.

\begin{proposition}[Statistics invariant under leaf insertion]\label{sense}
For each fixed $\Gamma$ there is a constant $C$ such that for all
large $n$ and $0\le m<\Gamma n$, every real statistic ignoring
leaves satisfies
\begin{equation}\label{leafvar}
 n(\E_m^s U-\E_{m+1}^s U)^2\le C(\Var_m^s U+\Var_{m+1}^s U).
\end{equation}
For a finite-valued statistic ignoring leaves, let $p,p'$ be its
laws at $m,m+1$. Then
\[
 n\sum_z(\sqrt{p(z)}-\sqrt{p'(z)})^2\le C .
\]
\end{proposition}

\begin{proof}
First work with independent draws and use $\E_m$ for expectation
at length $m$. Write $D(x)$ for the fraction of isolated vertices,
$J(x)$ for the number of occurrences whose first endpoint has degree
one, and $D_m=D(X_m)$, $B_{m+1}=J(X_{m+1})/(m+1)$.
Marking a uniform occurrence and considering its deletion gives
\begin{equation}\label{leaf}
 \E_m[D U]=\E_{m+1}\big[J U/(m+1)\big].
\end{equation}
Indeed the marked occurrence is a leaf of the specified orientation
precisely when its first endpoint was isolated before insertion.
Its conditional probability of being such a leaf is $D$.

Put $\rho=1-2/n$ and $d_m=\rho^m$. We claim
\begin{equation}\label{isolates}
 \E D_m=\E B_{m+1}=d_m,\quad
 \Var D_m\le 2/n,\qquad \Var B_{m+1}\le 8/n.
\end{equation}
The conditional mean of $D_{m+1}$ given $X_m$ is $\rho D_m$, and
the decrease is at most $2/n$. Hence the variance satisfies the
recursion with multiplier $\rho^2$ and additive term at most $4/n^2$,
giving the stated bound since $1-\rho^2\ge2/n$.
Use \eqref{leaf} with $U=1$ for the other mean. Two distinct
marked occurrences can both count towards $J$ only if both first
endpoints were isolated before either was inserted. This has
probability at most $\E D_{m-1}^2\le d_m^2+6/n$ for $m\ge1$.
The diagonal contribution to the variance is
$(d_m-d_m^2)/(m+1)\le2/n$. At $m=0$ both shares are constant.

Let $t=\E_{m+1}^s U$ and $Z(x)=\one_{\{x\ {\rm simple}\}}(U(x)-t)$.
This statistic ignores leaves. Write $h=\E_m^s U-t$. In \eqref{leaf}
for $Z$, subtract $d_m$ from both shares. Cauchy--Schwarz gives
\begin{align*}
 n(d_m\pi_m h)^2
 &\le 16\{\E_m Z^2+\E_{m+1}Z^2\}\\
 &\le 16\{\Var_m^s U+h^2+\Var_{m+1}^s U\}.
\end{align*}
For $n\ge4$, $d_m\ge e^{-4\Gamma}$. Use \eqref{birth} and absorb
$16h^2$ for large $n$ to obtain \eqref{leafvar}.

Finally compose the finite statistic with
$z\mapsto(\sqrt{p(z)}-\sqrt{p'(z)})/(\sqrt{p(z)}+\sqrt{p'(z)})$,
setting $0/0=0$. The difference of expectations equals the displayed
squared Hellinger distance without the factor $n$. The sum of the
second moments is at most that distance, proving the assertion.
\end{proof}

The success indicator ignores leaves, since their isolated endpoints
can be coloured last. Its variances at $m,m+1$ are each at most
$\min(P_{m+1},1-P_m)$ by monotonicity. Hence
\begin{equation}\label{relative}
 n\Delta_m^2\le 2C\min(P_{m+1},1-P_m)
                 \qquad(0\le m<\Gamma n).
\end{equation}
In particular the upper bound in \eqref{atom} follows, as does
\eqref{late} by \eqref{upper}, since $\mu=O(n)$ by \eqref{meancomp}.
The factor in \eqref{relative} matters for a small tail probability.

For fixed $u\in(0,1)$, \eqref{meancomp} and Chebyshev's inequality
give $K(u)=\mu+O(\sqrt n)$. Also $P_{K(u)}=u+O(n^{-1/2})$
by \eqref{relative}. For $0<u<v<1$ summing the upper bound
on $\Delta_m$ therefore gives $K(v)-K(u)\ge b\sqrt n$.
Taking independent copies of $H$, one at most $K(u)$ and the
other at least $K(v)$ with probability at least $u(1-v)$,
gives the variance lower bound by the mean squared difference.
Together with the restart estimate this proves the main theorem.

\section{Location and its dependence on the budget}\label{rateproof}

The variance bound locates the transition relative to a finite
mean. To pass to a limiting density we must control the extra
time bought by an error, even close to zero budget.

Use $M_n$ and $\Gamma_0$ as in Section~\ref{transfer}. The same
linear cap $\Gamma_0 n$ is used for every budget in $[0,Rn]$.
We give the finite estimates behind both \eqref{curve} and
\eqref{oneside}.

\subsection{An error in the common prefix}
For $j\ge1$ let $N_j=H_{j,L}-H_{j-1,L}$ count times at which the
optimum is exactly $j$. For $L\ge1$ we have
\begin{equation}\label{stage}
 j\,\E N_j^2\le L\,\E A_{j-1,L-1}^2 .
\end{equation}
Fix two times $i,l$ at level $j$. In an optimum at the later time,
all $j$ erroneous occurrences already belong to the common prefix
through $\min(i,l)$, since its minimum cost is $j$. Delete any of
these errors. Both optima drop to $j-1$, so reinsertion is fatal
at both shortened prefixes. Bound $j$ times the indicator of the
two level events by the number of such possible markings. Each
location in the common prefix, on deletion, gives an independent
word of length $L-1$ and an independent test edge. Its contribution
is bounded, after dropping all conditions except fatal reinsertion
at level $j-1$ in both shortened prefixes, by
$\E[a_{j-1}(X_{i-1})a_{j-1}(X_{l-1})]$ by \eqref{test}.
Sum over $i,l\ge1$ using $\min(i,l)\le L$ to obtain \eqref{stage}.

Take $n\ge2q$, $L=\Gamma_0n$ and integers $0\le r\le t\le Rn$.
Applying \eqref{emom} and summing the first moments with
$j^{-1/2}\le2(\sqrt j-\sqrt{j-1})$ gives
\begin{equation}\label{bud}
 (t-r)(1-e^{-n})\le M_n(t)-M_n(r)
 \le B\sqrt n(\sqrt t-\sqrt r).
\end{equation}
The lower bound holds because every intermediate level is visited
by time $L$ on failure for the larger budget, by \eqref{survive}.

\subsection{Splitting the vertices}
For $0\le s\le R$ set $r_n=\lfloor sn\rfloor$ and
$X(n)=M_n(r_n)/n$. Write $p_n(m)$ for the independent success
probability at budget $r_n$ after $m$ draws. Consider $n=a+b\ge12$
and $a,b\ge n/6$. We claim
\begin{equation}\label{split}
 p_n(m)\ge(1-6/n)^m\,\E[p_a(J)p_b(m-J)],
 \qquad J\sim{\rm Bin}(m,a/n).
\end{equation}
There is a corresponding bound $(1-6/n)^m p_{n-1}(m)$ when
one vertex is set aside.

In a word of $m$ draws replace a global draw by an internal one,
which first chooses a part with probabilities $a/n,b/n$ and
then a uniform pair in that part. Condition on all other pairs.
For cost different from $r_n$, success is constant on insertion.
At cost $r_n$ success means the endpoints belong to distinct
equality classes. Write $p,p^a,p^b$ for the proportions in these
classes among all vertices and in the respective parts.
The global success probability $U$ is
$n(1-\sum_w p_w^2)/(n-1)$, with analogous formulas for $U_a,U_b$.
Since $p=(ap^a+bp^b)/n$, concavity gives
\[
 (n-1)U\ge (a-1)U_a+(b-1)U_b .
\]
In particular $U\ge(1-6/n)(aU_a+bU_b)/n$.
For a singleton second part just restrict the global choice to
the first part, at cost $(n-2)/n$. Iterate the comparison one
draw at a time. Conditional on $J$, the two internal words are
independent and their budgets sum to at most $r_n$. This proves
\eqref{split} and its singleton version.

For $m\le\Gamma_0 n$ the prefactor in \eqref{split} is at least
$e^{-12\Gamma_0}$. We deduce that for a constant $C$ independent
of $s$,
\begin{align}
 X(n)&\ge\min(X(a),X(b))-C/\sqrt n
                   &&(a,b\ge n/6),\label{splitting}\\
 X(n)&\ge X(n-1)-C/\sqrt n .\label{single}
\end{align}
Indeed take $d=\min(X(a),X(b))$ and
$m=\lfloor dn-W\sqrt n\rfloor$ for a sufficiently large constant
$W\ge2(\Gamma_0+1)$. A negative value is trivial, and otherwise $m\le\Gamma_0 n$
since $dn\le\Gamma_0 n+6$. With probability at least $1/2$,
$|J-ma/n|\le W\sqrt n/12$ by the binomial variance bound. On
this event $J,m-J$ are each below their respective capped means by
at least $W\sqrt n/12$. They are within the caps, and Chebyshev's
inequality with \eqref{emom} gives both success probabilities
at least $1/2$. Thus $p_n(m)\ge e^{-12\Gamma_0}/8$. Applying the
variance bound to the parent gives $m\le M_n(r_n)+O(\sqrt n)$,
as required. For \eqref{single} take $d=X(n-1)$ and use the same
argument with all $m$ draws in the first part, noting $d\le\Gamma_0+1$.

Fix $k\ge12$. For $n=h k+j$ with $h\ge1$ and $0\le j\le h$,
\begin{equation}\label{tile}
 X(n)\ge X(k)-21C/\sqrt k+20C/\sqrt n.
\end{equation}
For $h=1$ this follows from \eqref{single}. Otherwise divide
the $h$ blocks of sizes $k$ and $k+1$ into groups of sizes
$\lfloor h/2\rfloor,\lceil h/2\rceil$. Each group has between
$n/6$ and $5n/6$ vertices. Apply \eqref{splitting} and induction,
using $20\sqrt{6/5}\ge21$. Every $n\ge k^2$ has such a representation.
Consequently $\liminf_n X(n)\ge X(k)-21C/\sqrt k$ for all such $k$.
The sequence is bounded, so it converges, with limit $c_q(s)$
satisfying $X(k)\le c_q(s)+21C/\sqrt k$.

By \eqref{meancomp} the same limit holds for the simple means, with
\eqref{oneside} after increasing the constant for bounded $n$.
The limit is independent of the choice of $R$. Passing to the
limit in \eqref{bud} proves \eqref{curve}. Comparing $r_n$
with an arbitrary budget sequence $r$ with $r/n\to s$ by \eqref{bud}
and \eqref{meancomp} gives the same limiting density. The variance
bounds prove the strict-side limits in both models. For the independent
model and $m$ beyond the cap, use \eqref{survive}.

\subsection{Onset of a positive cost}
In \eqref{curve} take $s=0$ and $t=r/n\le a\delta^2$, with $a$
small enough that $B\sqrt a\le1/4$ for $R=1$. By \eqref{oneside},
\[
 \mu_n(r)\le nc_q+\delta n/4+B\sqrt n+1 .
\]
If $\delta\sqrt n$ is sufficiently large, then
$m\ge(c_q+\delta)n$ puts $m$ at least $\delta n/2$ above the mean.
Apply \eqref{upper} at displacement $\delta n/2$ and use monotonicity.
For bounded $\delta\sqrt n$ enlarge the constant.
This proves \eqref{onset}.

\subsection{Separating the palettes}\label{palettes}

We prove the quantitative bounds
\begin{equation}\label{palette}
 c_3\ge\sqrt5/4,\qquad
 c_{q+1}\ge\sqrt{c_q(c_q+1)}\quad(q\ge3).
\end{equation}
The first is useful here simply because it is greater than $1/2$.
The second implies an increment of at least $1/3$, so the thresholds
go to infinity.

Use independent pairs at budget zero. Suppose $q\ge2$ and $c>0$
are such that, for every $n\ge a$ and $m\le cn$, the probability of
$q$-colourability is at least $1/2$, where $a\ge2$. Allow a new colour
and forbid it on a fixed vertex set $S$. We claim that whenever
$n\ge a$ and $m+|S|\le(c+1)a$, the probability of a proper colouring
respecting the bans is at least
\begin{equation}\label{price}
 \frac12-\frac{(a-1)m}{2cn(n-1)}.
\end{equation}
For $m\le cn$ just use the original colours. This includes the case
$|S|=n$. For $n=a$ and $m>ca$ the bound is negative. Otherwise
choose a vertex outside $S$ and assign it the new colour. Reveal the
positions and values of all its incident pairs, remove the vertex
and ban the new colour at its neighbours. The remaining $m'$ pairs
are conditionally independent and uniform on the remaining vertices.
The sum of their number and the new number of bans has not increased.
Apply induction on $n$ and average using $\E m'=m(n-2)/n$.
This gives exactly \eqref{price}.

The hypothesis holds for all sufficiently large $a$ if $q\ge3$ and
$0<c<c_q$, by the strict-side limits. For $q=2$ it holds at
$c=1/4$. Indeed, let $T_m$ be the largest over fixed vertices
of their expected component size. Decomposing paths from a vertex
by the first occurrence used and deleting that occurrence gives
$T_m\le1+(2m/n)T_{m-1}$, so $T_m\le2$ for $m\le n/4$.
A new edge can destroy bipartiteness only within a component,
since a component can be recoloured by a flip. The probability
of choosing such an edge is at most $(T_m-1)/(n-1)$.
Summing gives the claim.

Take $S=\varnothing$, $a=\lfloor n\sqrt{c/(c+1)}\rfloor$,
$m=\lfloor dn\rfloor$ with $0<d<\sqrt{c(c+1)}$. For large $n$
the size condition holds and \eqref{price} stays positive.
The strict-side limit for $q+1$ implies $d\le c_{q+1}$.
Taking suprema proves \eqref{palette}.

This completes the proof of Theorem~\ref{thm:location}.

\section{Gain from allowing more errors}\label{sec:slope}

Retaining edges between the parts of a random split
improves the interpolation bound. The gain comes from the
chance that an endpoint can change colour at no cost.

\subsection{Leaving edges between the parts}
We prove Theorem~\ref{thm:slope}. Throughout this section $V$ denotes the minimum number of errors
over all $q$-colourings, counting multiplicity. An ordinary draw is a
uniform pair of distinct vertices. We use the independent model so
that a single draw can be replaced while all others stay fixed.

Let $0<x\le y\le2x$. We compare density $y$ on $2n$ vertices
with density $x$ on each of two equal parts. For each of
$m=\lfloor2ny\rfloor$ independent draws, with probability
$\theta=1-x/y$ take a uniform pair between the parts. Otherwise
choose a part uniformly and make an ordinary draw within it.
Write $Y$ for the resulting multigraph and $X$ for the graph of $m$
ordinary independent draws on all $2n$ vertices.

A partial block interpolation, following Bayati, Gamarnik and Tetali
\cite[Proposition~2]{BGT}, gives
\begin{equation}\label{eq:slope-compare}
 \E V(X)\le \E V(Y)+m/n.
\end{equation}
Indeed, condition on all draws except the one being replaced. Put two
vertices in the same class if they receive equal colours in every
optimal colouring of the remaining draws. A new draw increases $V$
by one precisely when its endpoints are in the same class. Write
$\alpha,\beta$ for the vectors of class proportions in the two parts,
using the same index for each class in both parts. The probabilities
of separation for a uniform internal pair and a uniform pair between
parts are
\[
 I=\frac{n}{n-1}\left(1-\tfrac12\sum_i(\alpha_i^2+\beta_i^2)\right),
 \qquad C=1-\sum_i\alpha_i\beta_i .
\]
The inequality $2\alpha_i\beta_i\le\alpha_i^2+\beta_i^2$ gives
$C\ge(1-1/n)I$. Passing from our draw to an ordinary one increases
the weight of $C$ from $\theta\le1/2$ to $n/(2n-1)$. Thus the drop in
separation probability is at most $I/n\le1/n$. Replacing the draws
one at a time proves \eqref{eq:slope-compare}.

Let $Y_1,Y_2$ be the internal graphs. Let $B$ count the occurrences
between the parts for which both endpoints have degree at least $q$
in $Y$. Then
\begin{equation}\label{eq:slope-shift}
 qV(Y)\le qV(Y_1)+qV(Y_2)+B .
\end{equation}
Remove every occurrence between the parts excluded from $B$.
Each removal preserves $V$. In fact its low-degree endpoint still
has degree less than $q$ when the occurrence is removed. Any optimal
colouring after removal can be extended across the deleted edge by
recolouring that endpoint to avoid all its neighbours. On the remaining
graph, combine optimal internal colourings and shift the colours on
the second part cyclically. Each of the $B$ occurrences between parts
is monochromatic for exactly one of the $q$ shifts. Some shift therefore
adds at most $B/q$ errors.

\subsection{The endpoints of a marked edge}
For one draw the chance of hitting any given vertex is $1/n$.
For vertices $u,v$ in opposite parts their hit indicators $I_u,I_v$
have joint mean $\theta/n^2\le1/n^2$. Consequently after $k$ independent
draws their degrees $D_u,D_v$ satisfy
\[
 \E[f(D_u)g(D_v)]\le \E f(D_u)\,\E g(D_v)
\]
for increasing functions $f,g$. For one draw this is the covariance
inequality multiplied by $(f(1)-f(0))(g(1)-g(0))$. For the induction,
condition on the first draw and apply the inequality for the remaining
draws. Their two conditional means are increasing functions of
$I_u,I_v$, respectively, so the one-draw inequality applies.

Mark one occurrence. Given that it joins the parts and given its
endpoints, it contributes to $B$ if both endpoints have degree at
least $q-1$ among the other draws. Apply the product bound with the
two threshold indicators. Each marginal is binomial with $m-1$ trials
and hit probability $1/n$. Summing over marks and increasing the
number of trials gives, for fixed $D>y$ and $M=\lfloor2nD\rfloor$,
\[
 \E B\le m\theta\,\Pp\big(\operatorname{Bin}(M,1/n)\ge q-1\big)^2 .
\]
For $M\ge q$ the complementary probability is at least
\[
 e^{-M/(n-1)}\sum_{j=0}^{q-2}\frac{((M-q)/n)^j}{j!}.
\]
Indeed, use $1-1/n\ge e^{-1/(n-1)}$ and
$j!\binom Mj\ge(M-q)^j$ in each binomial mass. This lower bound
tends to $1-\rho_q(D)$, giving $\E B\le m\theta\,(\rho_q(D)^2+o(1))$.

\subsection{From cost to threshold}
Take $0\le s<t\le R$ with $c_q(t)<2c_q(s)$.
Choose $x<c_q(s)$ and $c_q(t)<y<2x$, and take $D>c_q(R)$
with $D>y$. Each internal edge count has mean $nx+O(1)$ and
variance $O(n)$. Given its count the internal graph has the ordinary
independent law. Since one extra draw changes $V$ by at most one,
replacing the count by $\lfloor nx\rfloor$ costs $O(\sqrt n)$ in
expectation. Below $c_q(s)$ the independent graph on $n$ vertices with
$\lfloor nx\rfloor$ draws has cost at most $\lfloor ns\rfloor$
with probability tending to one. Its cost is always at most the
number of draws. Above $c_q(t)$ the graph $X$ exceeds cost
$\lfloor2nt\rfloor$ with probability tending to one. Hence
\[
 \E V(Y_i)\le ns+o(n),\qquad \E V(X)\ge 2nt-o(n).
\]
Combining \eqref{eq:slope-compare} and \eqref{eq:slope-shift}, dividing
by $2n$ and passing to the limit gives
$q(t-s)\le(y-x)\rho_q(D)^2$. Let $x\uparrow c_q(s)$ and
$y\downarrow c_q(t)$, then $D\downarrow c_q(R)$.

For a general interval partition $[s,t]$ into pieces on each of which
the threshold increases by less than $1/2$. This is possible by
continuity, and $c_q(0)>1/2$ ensures the preceding argument applies
to each piece. Sum using the same $R$ to obtain \eqref{eq:slope}.
Since $\rho_q(c_q(R))<1$, the strict inequality follows.

\subsection{Optimality of the global slope}
For $0<d<c_q(t)$ the ordinary independent graph on $n$ vertices
with $\lfloor dn\rfloor$ edges has cost at most $\lfloor tn\rfloor$
with probability tending to one. For any fixed colouring, a draw
is monochromatic with probability at least $(n/q-1)/(n-1)$ by
Cauchy--Schwarz. If this probability is $p$ and $H$ is the cost of
the given colouring, then $\E e^{-zH}=(1-(1-e^{-z})p)^{\lfloor dn\rfloor}$.
Markov's inequality and $1-u\le e^{-u}$, summed over colourings,
bound the success probability by
\[
 \exp\left(n\log q+ztn
   -(1-e^{-z})\lfloor dn\rfloor\frac{n/q-1}{n-1}\right).
\]
The limiting exponent per vertex must be nonnegative. Thus
$(1-e^{-z})d\le q(\log q+zt)$, and $d\uparrow c_q(t)$ gives the
stated upper bound. For $t>0$ take $z=1/\sqrt t$. Since
$1-e^{-z}\ge z/(1+z)$, the strict increment from zero and the
upper bound give
\[
 q<\frac{c_q(t)}{t}
 \le q\left(1+\frac{1}{\sqrt t}\right)
       \left(1+\frac{\log q}{\sqrt t}\right).
\]
This proves the limit.

\section{Uniform slopes at large budgets}\label{sec:chord}
To bound every chord from above, we compare budgets by
thinning a single graph, as in~\cite[proof of Corollary~14]{KM}.
This avoids an error that would grow when the endpoints approach
each other. Write $A_n(m)$ for the expected minimum cost after $m$ independent
draws on $n$ vertices. For $m\ge1$ fix an optimal colouring, then
discard one uniformly chosen occurrence. Conditional on the graph,
the probability of discarding an error of this colouring is $V/m$.
Optimising again can only decrease the cost. The retained graph has
the law of $m-1$ independent draws, so
$mA_n(m-1)\le (m-1)A_n(m)$. Iteration gives
\[
 mA_n(k)\le kA_n(m)\qquad(0\le k\le m).
\]
Fix $0\le s<t$. Choose positive densities $x,y$ with
$c_q(s)<x<y<c_q(t)$, possible by Theorem~\ref{thm:slope}.
Take $k=\lfloor nx\rfloor$ and $m=\lfloor ny\rfloor$. The
strict-side limits give $A_n(k)\ge ns-o(n)$ and $A_n(m)\le nt+o(n)$.
Divide the last display by $n^2$ and pass to the limit to get
$ys\le xt$. Sending $x$ down to $c_q(s)$ and $y$ up to $c_q(t)$
proves $s c_q(t)\le t c_q(s)$, the desired upper bound after
rearrangement. The lower bound and $c_q(t)/t\to q$ follow from
Theorem~\ref{thm:slope}. Both bounds hold independently of $s$,
which gives the uniform conclusion.

\section{The probability of a crossing at a specified step}\label{locproof}

To prove Theorem~\ref{window}, it remains to give lower bounds.
The lower bound on the jump $\Delta_m$ requires more than a variance
bound. We show that the mass of a crossing can be moved from one
size to either adjacent size at a controlled cost. Throughout this
section $n$ is large. By \eqref{palette}, monotonicity in the budget
and Section~\ref{rateproof}, we may fix $\Gamma$ so that
\[
 3n/8\le\mu\le(\Gamma-1)n,\qquad \Gamma n<N
\]
uniformly for $r\le Rn$. As in Section~\ref{transport}, $\E_m$ refers
to the independent model.

\subsection{A leaf-invariant crossing test}
Put
\[
 U(x)=\one_{\{x\ {\rm simple},\ V(x)\le r\}},\qquad
 T(x)=\E_e\big[\one_{\{x+e\ {\rm simple}\}}\, c(x,e)\big].
\]
Both statistics ignore leaves. For $T$, add a leaf at an isolated
vertex $v$. A test edge missing $v$ has unchanged effect on both
simplicity and the optimum. A test edge incident to $v$ cannot
raise the optimum in either word. Indeed $v$ has final degree
at most two and can be coloured last since $q\ge3$. Moreover,
\begin{equation}\label{jumptest}
 \E_m T=\pi_{m+1}\Delta_m,\qquad
 0\le T(x)\le U(x)-\E_e U(x+e).
\end{equation}
The identity follows by conditioning the extended word on simplicity.
The inequality accounts also for losses of simplicity with no crossing.

For a multiset $x$ of size $m$ use
\[
 I(x)=(m+1)D(x),\qquad
 G(t)=\{x:|I(x)-\beta|+|J(x)-\beta|\le t\}
\]
with $\beta$ to be chosen. The quantity defining $G(t)$ changes by
at most $L_0=2\Gamma+5$ on insertion up to length $\Gamma n$.
Indeed at most two isolates are lost, and at most two existing
oriented leaves can cease to count, while at most one is added.
Write $w_m(t)=\E_m[T\one_{G(t)}]$. Multiplying the marking
identity \eqref{leaf} by $m+1$ pairs the weights $I$ before
insertion and $J$ after insertion. Restrict either side to $G(t)$.
Every corresponding word on the other side belongs to $G(t+L_0)$.
Since $T$ is unchanged across each marked insertion, this gives
\begin{equation}\label{carry}
 (\beta-t)w_m(t)\le(\beta+t+L_0)w_{m\pm1}(t+L_0)
\end{equation}
for either sign whenever both lengths lie in the range.

\subsection{Locating mass on words with typical leaf counts}
Fix $D_0$ large and put
$l=\lfloor\mu-D_0\sqrt n\rfloor$, $u=\lfloor\mu+D_0\sqrt n\rfloor+1$.
Then $P_u-P_l\ge1/2$ by \eqref{meancomp}. By \eqref{birth} and
\eqref{jumptest},
\[
 \sum_{m=l}^{u-1}\E_m T\ge e^{-8\Gamma^2}/2.
\]
Set $\beta=(l+1)\rho^l\ge bn$ since $l\ge n/4$. By \eqref{isolates}
the expected value of $|I-\beta|+|J-\beta|$ at length $l$ is
$O(\sqrt n)$. Here $J$ has mean $l\rho^{l-1}$, within $O(1)$
of $\beta$. Choose $t_m=A\sqrt n+L_0(m-l)$. We have
\begin{align*}
 \sum_{m=l}^{u-1}\E_m[T\one_{G(t_m)^c}]
 &\le\sum_{m=l}^{u-1}\E\big[\one_{\{X_l\notin G(t_l)\}}
               (U(X_m)-U(X_{m+1}))\big]\\
 &\le \Pp(X_l\notin G(t_l))\le C/A .
\end{align*}
Indeed a bad word at $m$ must have been bad at $l$. The conditional
inequality in \eqref{jumptest} applies with the bad event at $m$,
and $U$ is nonincreasing along a word. This telescoping is essential
because the total crossing mass is only of constant order.
Taking $A$ sufficiently large gives an index $h\in[l,u)$ with
\begin{equation}\label{seed}
 w_h(t_h)\ge b/\sqrt n,\qquad t_h\le C\sqrt n .
\end{equation}

\subsection{Transport to a prescribed length}
Let $k=|m-h|$ and $t'=t_h+L_0 k$. For $|m-\mu|\le\eta n$ with
$\eta$ sufficiently small, $t'\le\beta/2$. Iterate \eqref{carry}
$k$ times, using $t_h+i L_0$ at step $i$. The product of the
ratios is at least $\exp(-C k t'/n)$, since
$\log((\beta+t')/(\beta-t'))\le4t'/\beta$.
By \eqref{jumptest} and \eqref{seed},
\[
 \Delta_m\ge w_m(t')\ge b n^{-1/2}\exp(-C k t'/n)
                       \ge b' n^{-1/2}\exp(-B z_m^2).
\]
This proves \eqref{atom}. Shrink $\eta$ once more and sum over the
$\lfloor\sqrt n\rfloor+1$ indices immediately before $m$ or starting
at $m$. Their squared distances in units of $n$ are at most
$2z_m^2+8$. This gives \eqref{both} and completes Theorem~\ref{window}.

\section{Limiting probabilities}\label{limits}

We prove Theorem~\ref{location}. Chebyshev's inequality gives the extreme limits of $P_m$ when
$z_m\to\pm\infty$. Conversely, on a subsequence on which $z_m$
is bounded below, monotonicity and \eqref{both} at a fixed multiple
of $\sqrt n$ below $\mu$ bound $P_m$ away from zero.
The reverse argument handles the limit one.
If $P_m\to u\in(0,1)$, then $|m-\mu|=O(\sqrt n)$ by the same variance
bound. Recall $P_{K(u)}=u+O(n^{-1/2})$. For any fixed $D$,
\eqref{atom} yields
\[
 b_D\,\frac{|m-j|}{\sqrt n}\le |P_m-P_j|
       \le B\,\frac{|m-j|}{\sqrt n}
       \qquad(|m-\mu|,|j-\mu|\le D\sqrt n).
\]
Apply this with $j=K(u)$ for the interior equivalence, since
$K(u)=\mu+O(\sqrt n)$. The interior limits are achieved at the
corresponding quantiles. For $u=0,1$ take the integer parts of
$\mu-n^{3/4}$ and $\mu+n^{3/4}$, respectively, which are valid
lengths for all sufficiently large $n$. If $r/n\to s$ all these
sequences have limiting density $c_q(s)$. Finally \eqref{oneside}
puts $\lfloor n c_q(s)\rfloor$ at least at $\mu-B\sqrt n-2$
for $r=\lfloor sn\rfloor$. Monotonicity and \eqref{both} give the
asserted positive lower bound uniformly in $s$. This completes
the proof.

\section{The chromatic number at fixed density}\label{sec:chromatic}

To distinguish adjacent chromatic numbers we must show that
the transitions for successive palettes occur at different
densities. At the lower endpoint we need the separate
obstruction to colouring with two colours.

\subsection{The lower boundary for three colours}
Let $m/n\to c>1/2$. We give the odd-cycle argument
in the same independent model. Fix an odd $\ell\ge3$. Count injections
of a labelled $\ell$-cycle into the vertices, weighted by the product
of the multiplicities of its sides. If $Y$ is the count and $(x)_j$
denotes the falling factorial, then
\[
 M=\E Y=(n)_\ell(m)_\ell/N^\ell\ \longrightarrow\ (2c)^\ell .
\]
Indeed each injection chooses different occurrences for its sides.
Biasing the word by $Y/M$ therefore amounts to planting one uniformly
labelled cycle at distinct uniform positions and leaving $m-\ell$
independent draws. Its expected count equals $\E Y^2/M$.

Classify a counted cycle by which of its sides use the planted
occurrences. Without any, the contribution is at most $M$.
With all of them there are at most $\ell^2$ choices, since the
first two vertices determine the traversal. A nonempty proper
set of $k$ sides contains at least $k+1$ vertices. Once its planted
occurrences and orientations have been chosen, at most
$O_\ell(n^{\ell-k-1})$ embeddings remain. The other sides contribute
at most $(m/N)^{\ell-k}$ in expectation. Thus
$\Var Y\le M(\ell^2+O_{\ell,c}(1/n))$. A bipartite graph has $Y=0$.
Taking the upper limit of its probability gives at most
$\ell^2/(2c)^\ell$. Send $\ell$ to infinity through odd integers,
then condition on simplicity using \eqref{birth}.

\subsection{Distinguishing the possible values}
Write $P_m^{(q)}$ for failure at budget zero and palette $q$.
For valid lengths $m$,
\[
 \Pp(\chi(G_{n,m})=q)=P_m^{(q-1)}-P_m^{(q)}.
\]
At a limiting density strictly between $c_{q-1}$ and $c_q$, the
terms on the right tend to one and zero, respectively, by the
strict-side limits and the odd-cycle argument for $q=3$. At $c_q$,
\eqref{palette} gives $P_m^{(q-1)}\to1$ and $P_m^{(q+1)}\to0$.
Thus the probabilities of $q$ and $q+1$ differ by $o(1)$ from
$1-P_m^{(q)}$ and $P_m^{(q)}$, respectively. Theorem~\ref{chromatic}
follows.

\section{A common shift of the observed path}\label{sec:path}

For Theorem~\ref{thm:path} we must preserve the law of the
entire edge ordering while reserving enough independent coins
to shift the path. We reserve edges with an endpoint
that appears nowhere else in the entire word.

\subsection{Finding leaves in reserved positions}
Here is a useful bounded differences estimate. If $f$ is a function
of $M$ independent draws and changing one coordinate changes $f$ by
at most three, then
\begin{equation}\label{eq:bd}
 \E \exp\{\theta(\E f-f)\}\le \exp(18 M\theta^2)
          \qquad (0\le\theta\le1/6).
\end{equation}
For one draw put $x=\theta(\E f-f)$. Then $|x|\le1/2$, so
$e^x\le 1/(1-x)\le1+x+2x^2$. Take expectations. In general condition
on the first draw, apply induction to the rest and use the one-draw
bound for the conditional mean, whose range has length at most three.

Use $M=L+t$ oriented draws. Call one of the last $t$ positions
eligible if the first endpoint of its edge occurs in no other
position in the entire word. Write $B$ for the number eligible.
In the independent model
\[
 \E B=t(1-2/n)^{M-1}\ge a n
\]
for some $a>0$ depending only on $D,\Gamma$ and all large $n$.
Changing one draw can destroy eligibility at that position and at
most one other position per new endpoint. Indeed, eligible positions
have distinct first endpoints. Interchanging the words proves
$|\Delta B|\le3$ for this change.

By \eqref{eq:bd} and exponential Markov,
\[
 \Pp(B<an/2)\le \exp(18M\theta^2-\theta an/2)\le e^{-c_0 n}
\]
for sufficiently small fixed $\theta>0$ and some $c_0>0$.
Since $M\le2\Gamma n$, conditioning on no repeated unordered edge
costs a constant factor by \eqref{birth}. Thus we can choose $c>0$
so that $b=\lceil cn\rceil\le\min(t,an/2)$ and
$2\Pp(B<b)\le e^{-cn}$ in the simple model for all large $n$.

\subsection{Reordering the word}
Work henceforth with a uniform simple word of length $M$. Toss
independent fair coins for the last $t$ positions. Place the tails
before the first $L$ positions and the heads after them, preserving
order within each group. For each coin string this is a fixed
permutation of positions. The reordered word therefore has the
original law.

If $B\ge b$, mark $b$ eligible positions according to a fixed rule
depending on the word alone. Reveal the word and the unmarked coins.
Let $A$ be the number of unmarked heads. Define $Y_i$ to consist of
the unmarked tails together with the first $\min(L,i+A)$ of the
original $L$ positions. These multisets are nested.
The number $J$ of marked heads has conditional law
$\mathrm{Bin}(b,1/2)$. For $t\le m\le L$ the reordered prefix has
$t-A-J$ tails and exactly $m-t+A+J$ of the original $L$ positions.
Every marked tail can be deleted without changing $U$, since its
first endpoint appears nowhere else. The resulting multiset is
$Y_{m-t+J}$ for every $m$ simultaneously.

On $B<b$ take a constant path and use fresh independent
coins for $J$. Its conditional law is the same on both events, hence
$J$ is independent of $Y$. The two tests agree on $B\ge b$ and differ
by at most two otherwise. This gives the asserted error.

\section{Sharp bounds on differences}\label{sec:differences}

The shift in Theorem~\ref{thm:path} is independent of the
path. To control a difference of order $k$, split the shift
into $k$ independent blocks. Related uses of independent summands for local
limits appear in R\"ollin and Ross \cite[Section~4.4]{RR} and
Bollob\'as and Riordan \cite[Lemma~5.4]{BR}. Stronger estimates
for differences of binomial averages alone follow from the
discrete covariance identities of Afendras, Papadatos and
Papathanasiou \cite[Theorem~4.1 and Example~4.2]{APP}.

\subsection{One difference per block of coins}

For a bounded sequence $g$ on the nonnegative integers, write
\[
 S_b g(i)=\E g(i+J_b),\qquad J_b\sim\operatorname{Bin}(b,1/2).
\]
Take $J_0=0$. These averages commute with forward differences and
satisfy $S_aS_b=S_{a+b}$ by independence. The estimate we need is
\begin{equation}\label{eq:coin-difference}
 \|\nabla S_b g\|_\infty
 \le \frac{2}{\sqrt{b+1}}\|g\|_\infty .
\end{equation}
Indeed, give each of $b+1$ fair flips a sign, $+1$ for heads and
$-1$ for tails. Their sum is $Z=2J_{b+1}-(b+1)$. Averaging one
sign times $g(i+J_{b+1})$ over that flip subtracts the two
possible values of $g$ and divides the difference by two.
Averaging over the other flips and summing over the choice of sign gives
\[
 \E[Zg(i+J_{b+1})]=\frac{b+1}{2}\,\nabla S_b g(i).
\]
Since $\E Z^2=b+1$, Cauchy--Schwarz proves
\eqref{eq:coin-difference}.

Apply Theorem~\ref{thm:path} with $t=m$ and $L=\Gamma n$.
For $f(i)=\E_i^s U$ use the statistic $U$ with values in $[-1,1]$,
and test its path by evaluation at each coordinate. The prefix of
a uniform word has the uniform law at its own length, since every
prefix has the same number of completions. Averaging $U$ on the
random path before translation gives a single sequence $g$ with
$\|g\|_\infty\le1$ and
\[
 |f(m+i)-S_b g(i)|\le e^{-cn}
 \qquad(0\le i\le L-m),\qquad b\ge cn.
\]
Here $c>0$ depends only on $D,\Gamma$. The same $g$ works at all
the displayed indices because the random path is common to the tests.

Put $a=\lfloor b/k\rfloor$. Use $k$ blocks of $a$ flips each and
average over any remaining flips. Apply \eqref{eq:coin-difference}
to one block for each difference. Taking a difference at most doubles
the error on the remaining interval. Since $m+k\le L$,
\[
 |\nabla^k f(m)|\le
 \left(\frac{2}{\sqrt{a+1}}\right)^k+2^k e^{-cn}
 \le \left(4\sqrt{\frac{k}{cn}}\right)^k .
\]
Indeed $k(a+1)>b\ge cn$ and $e^{-2x}\le1/x$ for $x=cn/k>0$.
The argument includes $k>b$, when the blocks are empty.
For the failure probability take $U=\one_{\{V>r\}}$, which ignores
leaves because an isolated endpoint can be coloured last.

\subsection{A matching difference in the central window}

Fix $q,R,k$ as in Theorem~\ref{thm:differences}.
Write $\Var H\le C_0n$ with $C_0>0$ uniform in the budget. Set
$\varepsilon=2^{-k-1}$, $A=\sqrt{C_0/\varepsilon}$ and
\[
 l=\lfloor\mu-A\sqrt n\rfloor,\qquad s=\lfloor2A\sqrt n\rfloor+2.
\]
We have $l+s\ge\mu+A\sqrt n$. Since $\mu$ is bounded above and below
by positive multiples of $n$, the indices from $l$ to $l+ks$ lie
between $1$ and $\binom n2$ for large $n$. Chebyshev's inequality
gives $P_l\le\varepsilon$ and $1-P_i\le\varepsilon$ for all
$i\ge l+s$. On $l,l+s,\ldots,l+ks$ the sequence $P$ therefore
differs by at most $\varepsilon$ from $0,1,\ldots,1$.
The $k$th difference of the latter sequence has absolute value one,
so
\[
 |\nabla_s^k P_l|\ge1-2^k\varepsilon=1/2 .
\]
Expanding each stride as a telescoping sum of $s$ unit differences
gives
\[
 |\nabla_s^k P_l|
 \le s^k \max_{l\le m\le l+k(s-1)} |\nabla^k P_m| .
\]
Every such index lies within $O_{q,R,k}(\sqrt n)$ of $\mu$, and
$s\le (2A+2)\sqrt n$. This proves the lower bound in
Theorem~\ref{thm:differences}.

\section{Local limits of the transition}\label{sec:profiles}

The bounds on differences give compactness at every fixed
order. To recognise successive limits as derivatives of a
single function, we keep a quadratic remainder that holds
uniformly on the discrete mesh.

\subsection{A quadratic estimate on the mesh}

Put $s=\sqrt n$ and
\[
 z_n(x)=\frac{m_n(x)-\mu}{s},
 \qquad G_{n,k}(x)=s^k\nabla^k P_{m_n(x)} .
\]
In particular $G_{n,0}=F_n$. The mean bounds give
$3n/8\le\mu\le(\Gamma-1)n$ for some integer $\Gamma$ depending
only on $q,R$, once $n$ is large. On any fixed compact interval
we thus have $|z_n(x)-x|\le 1/s$. For each fixed $k$ the rounded
indices $m$ and all indices between them satisfy $n\le 4m$ and
$m+k+2\le\Gamma n$ for large $n$. By
Theorem~\ref{thm:differences}, with $D=4$,
\[
 |G_{n,k}(x)|\le M_k,\qquad
 M_0=1,\qquad M_k=(C\sqrt k)^k\quad(k\ge1),
\]
where $C$ is independent of the order and the interval.

Write $d=z_n(y)-z_n(x)$. A step of length $1/s$ on the mesh
changes the value of order $k$ by $1/s$ times the value of
order $k+1$ at the left endpoint. Summation gives
\begin{align}
 |G_{n,k}(y)-G_{n,k}(x)|&\le M_{k+1}|d|,
 \label{eq:profile-increment}\\
 |G_{n,k}(y)-G_{n,k}(x)-dG_{n,k+1}(x)|&\le M_{k+2}d^2 .
 \label{eq:profile-remainder}
\end{align}
Indeed, there are $s|d|$ steps. In the sum for the first increment,
replacing each value of order $k+1$ by its value at $x$ costs at
most $M_{k+2}|d|$ per value by \eqref{eq:profile-increment}.
The same estimate holds when the sum runs backwards.

\subsection{Identifying the limits}

Since $0\le F_n\le1$, a diagonal subsequence converges at every
rational point. By \eqref{eq:profile-increment}, this subsequence
is Cauchy at each real $x$. Indeed, at a fixed rational $y$ near
$x$ the cost of replacing $F_n(x)$ by $F_n(y)$ is at most
$M_1(|y-x|+2/s)$.

Take any subsequence along which $F_n$ converges pointwise to $F$.
Suppose $G_{n,k}$ converges pointwise to $g$. At each fixed $x$,
the sequence $G_{n,k+1}(x)$ is bounded. For any limit point $a$
of this sequence, take a further subsequence giving that limit.
Passing to the limit in \eqref{eq:profile-remainder} gives
\[
 |g(y)-g(x)-(y-x)a|\le M_{k+2}(y-x)^2\qquad(y\in\R).
\]
Hence $g'(x)=a$. All limit points agree, so $G_{n,k+1}(x)$
converges to $g'(x)$ along the given subsequence. Induction from
$k=0$ gives convergence to $F^{(k)}$ and
$|F^{(k)}|\le M_k$ at every order. Convergence is locally uniform.
Indeed, if $x_n\to x$, then \eqref{eq:profile-increment} gives
$G_{n,k}(x_n)-G_{n,k}(x)\to0$. Continuity of $F^{(k)}$ and
compactness give the assertion.

\subsection{The density and the entire extension}

Chebyshev's inequality with $\Var H\le Vn$ gives, on passing to
the limit, $x^2 F(x)\le V$ for $x<0$ and
$x^2(1-F(x))\le V$ for $x>0$. Thus the nondecreasing limit $F$
has endpoint values $0$ and $1$. At each fixed $x$ the local
mass bound applies for large $n$ since $|m_n(x)-\mu|=O_x(\sqrt n)$.
Multiplying by $s$ and using $z_n(x)\to x$ gives
$F'(x)\ge b e^{-B x^2}$. For $x>0$ the index is eventually at
least $\mu$, so the late mass bound gives $F'(x)\le B e^{-b x^2}$.
At zero the upper estimate follows from the local mass bound.
Decreasing $b$ and increasing $B$ if necessary gives common constants.

Finally, $k^k/k!\le e^k$ by the exponential series. For $k\ge1$
and any $t\ge0$,
\[
 \frac{M_k t^k}{k!}\le
 \left(\frac{eCt}{\sqrt k}\right)^k.
\]
The Taylor series of $F$ at zero therefore converges absolutely
on every complex disc. At a real $x$, Taylor's theorem bounds
the remainder through order $k-1$ by $M_k |x|^k/k!$, which
tends to zero. The series gives the required entire extension.
This proves Theorem~\ref{thm:profiles}.

\section{A common delay for the first failure times}\label{sec:joint}

The path shift controls observations on a linear interval.
To use it for all the crossing times at once, we must bound
the chance that any crossing occurs outside this interval.

\subsection{Locating all crossings at once}

The first failure time equals the number of feasible prefixes, including
the empty one, since adding edges cannot restore feasibility. Enlarging
the palette or the budget preserves every feasible colouring. Thus
\[
       H_{p,0}\le H_i\le H_{Q,Rn}\qquad(i\in I_n).
\]
Put $A=a(p)$, $t=\lfloor n/128\rfloor$, $\Gamma=4Q(Q+R+1)$ and
$L=\Gamma n$. We show that
\begin{equation}\label{eq:joint-window}
       \Pp\{\text{some }H_i\notin(t,L]\}=O(n^{-A}).
\end{equation}

First sample edges independently and uniformly from the $N=\binom n2$
possible pairs. Conditioning on no repetitions through
$L$ costs a constant factor by \eqref{birth}.

Suppose the graph at time $m\le t$ is not $p$-colourable. A smallest
induced subgraph witnessing this has $k\ge p+1$ vertices and minimum
degree at least $p$, since a colouring extends over a vertex of smaller
degree. Even counting multiplicities, this forces at least
$pk/2=k+(p-2)k/2\ge k+A$ edges.
For a fixed $k$-set let $X$ count its internal edges. Each draw lands
inside with probability $s\le(k/n)^2$. With $u=128n/k$,
\[
  \E u^X=(1+s(u-1))^m\le e^{msu}\le e^k .
\]
By Markov's inequality and a union bound, the probability of such a
witness of size $k$ is at most
\[
  \binom nk e^k\left(\frac{k}{128n}\right)^{k+A}
  \le \frac{e^{2k}k^A}{128^{k+A}n^A}
  \le \frac{A!\,2^{-k}}{n^A}.
\]
Here $\binom nk(k/n)^k\le k^k/k!\le e^k$, $k^A\le A!e^k$ and
$e\le4$. The failure probability under independent sampling is at most
$2A!/n^A$.

At time $L$, a fixed $Q$-colouring makes a random edge monochromatic
with probability at least $1/(2Q)$ for $n\ge2Q$, by Cauchy--Schwarz
on its colour class sizes. For its number $X$ of monochromatic draws,
$\E e^{-X}\le e^{-L/(4Q)}$. The probability that some colouring
has $X\le Rn$ is at most $Q^n e^{Rn-L/(4Q)}\le e^{-n}$.
Conditioning at each endpoint proves \eqref{eq:joint-window}.

\subsection{Reading the crossings from a translated path}

\begin{proof}[Proof of Theorem~\ref{thm:joint-shift}]
The vector of failure indicators is invariant under inserting a leaf, since
the new vertex can avoid its neighbour's colour. For large $n$ we have
$n\le256t$ and $L+t\le N$. The first $L+t$ edges of the full process,
oriented independently, have the uniform simple word law.

Apply Theorem~\ref{thm:path} to this vector on $[t,L]$. Write
$U$ for the original path and $V$ for the approximating path. At time
$m$, $V_m$ records failures in the hidden increasing graph process
$Y$ at index $m-t+B$, where $B\sim\mathrm{Bin}(b,1/2)$ is independent
of $Y$ and $cn\le b\le t$. Let $k_i$ be the first hidden failure
index for coordinate $i$, using zero if it never fails. Set
\[
   Z_i=t-b+k_i,\qquad J=b-B .
\]
Then $Z$ is nonnegative and independent of $J$, which has the same law
as $B$.

Call a path good if every coordinate is feasible at $t$ and infeasible
at $L$. On a good path let $T$ record the first failures.
Then $T(U)=H$ whenever $U$ is good. Whenever $V$ is good, monotonicity
gives $B<k_i\le L-t+B$, hence
\[
   T_i(V)=t+k_i-B=Z_i+J .
\]
For $|f|\le1$, test the path by $f(T)$ when good and by $-1$
otherwise. Its value on $V$ is at most $f(Z+J\mathbf 1)$. Its value
on $U$ is at least $f(H)-2\mathbf 1_{\{U\text{ is bad}\}}$. Thus
\[
   \E f(H)-\E f(Z+J\mathbf 1)
      \le e^{-cn}+2\Pp\{U\text{ is bad}\}=O(n^{-A})
\]
by \eqref{eq:joint-window}. Apply the argument to $-f$ for the reverse
inequality. Conditional on $Z$ and all but the first coin of $J$,
reversing this coin preserves every difference and reverses every parity.
The test $x\mapsto(-1)^{x_i}g(D(x))$ therefore has mean zero on the
approximating experiment, proving the parity claim.
\end{proof}

\section{Why the approximation error is optimal}\label{sec:obstruction}

Liu \cite[Appendix~D.2]{L} used an isolated $K_{q+1}$, with probability
of order $n^{-a(q)}$, to rule out high restart moments. Here this
obstruction gives the optimal error for a common independent delay.

\begin{proof}[Proof of Theorem~\ref{thm:shift-obstruction}]
Put $v=p+1$, $h=\binom v2$ and $A=a(p)=h-v$.
Fix an integer $d\ge\max\{128,8ve^8,8/\lambda\}$ and put
$m=\lfloor n/d\rfloor$. First draw the edges independently and uniformly.
For a fixed $v$-set $S$, let $A_S$ be the event that the word is
simple and its unique copy of $K_v$ is on $S$. Let $p_S$ be the
probability of $A_S$ when the $h$ edges on $S$ are planted among
$m-h$ independent draws. Then
\[
   \Pp(A_S)=\frac{(m)_h}{N^h}\,p_S ,
\]
where $(m)_h=m(m-1)\cdots(m-h+1)$. Indeed, assign the $h$ distinct
edges injectively to positions. Each successful word has exactly one
such assignment.

The remaining draws have no repetitions with probability at least $e^{-8}$.
Their expected total degree on $S$ is $2v(m-h)/n\le 2v/d$, and they fail
to admit $p$ colours with probability at most $2A!/n^A$ by the early
bound above. With probability at least $e^{-8}/2$ for large $n$, they
are therefore simple, avoid $S$ and admit $p$ colours. Planting then
makes the desired unique clique, since the remaining graph has no $K_v$
and no edge joins it to $S$. In particular $p_S\ge e^{-8}/2$.

The events for distinct $S$ are disjoint and imply failure of proper
$p$-colourability. They already require simplicity, so conditioning on
simplicity can only increase their total probability. Consequently, for
some $\rho>0$ and all large $n$,
\[
   \Pp\{H_{p,0}\le m\}\ge \binom nv\frac{(m)_h}{N^h}\frac{e^{-8}}2
      \ge \rho n^{v-h}=\rho n^{-A}.
\]
For $b\ge\lambda n$ and $z_{p,0}\ge0$, the binomial tail satisfies
\[
   \Pp\{z_{p,0}+J\le m\}
     \le e^m\left(\frac{1+e^{-1}}2\right)^b
     \le e^{m-b/4}\le e^{-\lambda n/8}.
\]
Subtracting proves the assertion with $\eta=\rho/2$.
\end{proof}

\section{A criterion for the early tail}\label{sec:early}

An early obstruction has to consume the whole error budget.
Comparing the process at different budgets makes that cost
visible even far below the mean.

\subsection{Comparing two budgets}
Write $P_m(r)$ to display the budget. Choose an integer $\Gamma\ge R+1$
such that $\mu_n(r)+1\le\Gamma n$ for all large $n$, uniformly for
$r\le Rn$, by \eqref{meancomp}. For $s\le r$ and $m\le\mu_n(r)$,
\begin{equation}\label{eq:twocost}
 P_m(r)(1-P_m(s))\le B\exp\{-b(r-s)^2/n\}.
\end{equation}
Indeed, in the independent model changing one draw changes $V$ by
at most one. Apply \eqref{eq:bd} to $V$ and $-V$. Bound the events
$V>r$ and $V\le s$ by exponential Markov and condition each on
simplicity using \eqref{birth}. In the product, the terms containing
$\E V$ cancel, giving the upper bound
\[
 \exp\{16\Gamma^2+36m\theta^2-\theta(r-s)\}.
\]
Take $\theta=(r-s)/(72(\Gamma+1)n)$ to obtain \eqref{eq:twocost}.

By \eqref{meancomp} and \eqref{bud},
\[
 \mu_n(r)-\mu_n(s)\le B\sqrt n(1+\sqrt r-\sqrt s).
\]
Hence for a large enough constant $W\ge1$, Chebyshev's inequality
and \eqref{meancomp} give
\[
 1-P_m(s)\ge1/2\quad\text{whenever}\quad
 w:=\mu_n(r)-m\ge W\sqrt n(1+\sqrt r-\sqrt s).
\]
For $x$ as in \eqref{eq:early-cost}, suppose
$x>4W(1+\sqrt R)\sqrt n$. Otherwise \eqref{eq:early-cost} follows
by increasing $B$. Then $r>0$, $w\ge2W\sqrt n$, and we can take
$j=\lfloor x/(2W)\rfloor$, $s=r-j$. We have $j\ge x/(4W)$ and
\[
 \sqrt r-\sqrt s\le j/\sqrt r\le w/(2W\sqrt n).
\]
This choice gives $1-P_m(s)\ge1/2$, so \eqref{eq:twocost} proves
\eqref{eq:early-cost}.

\subsection{A small set that forces early failure}

Put $u=r+1$, $\Gamma=16q(q+2)$, $K=4\Gamma+4$ and $C=2\Gamma K$.
Suppose $Cu\le\min(m,n)$ and $m\le\binom n2$. Fix a set of
$k=Ku$ vertices and put $L=\Gamma k$, so $2L=Cu$.
Consider the event that the first $L$ edges all lie in this set.
Given that the first $j$ edges lie there, the probability that the
next one does too is
\[
 \frac{k(k-1)-2j}{n(n-1)-2j}
 \ge \frac{k^2}{2n^2}
 \ge \left(\frac{2u}{n}\right)^2
 \qquad(0\le j<L).
\]
Indeed $k\ge4\Gamma+4$ and $k\ge4u$.

Conditional on this event the prefix is a uniform simple graph
process on the chosen vertices. Since $k\ge2q$ and $r\le k$,
the long-horizon survival bound with budget at most $k$ gives
probability at most $e^{-L/(16q)}<1/2$ of staying within budget.
Every colouring of the full graph restricts to a colouring of
the prefix. Failure there forces failure by $m$, so
\[
 P_m\ge \frac12\left(\frac{2u}{n}\right)^{2L}
       \ge \left(\frac{u}{n}\right)^{Cu}.
\]

\subsection{Necessity and sufficiency}
For $r\ge\alpha n$ we have
$x\ge\min(\alpha/\Gamma,\sqrt\alpha)(\mu-m)$.
Thus \eqref{eq:early-cost} gives the assertion for $P_m$ in
\eqref{eq:early-positive}. For the jump, use
$n\Delta_m^2\le B P_{m+1}$ from \eqref{relative} and apply the
same bound one step later if $\mu-m\ge2$. For $\mu-m<2$ use the
uniform jump bound. This proves sufficiency.

Conversely suppose the upper bound holds on an interval of length
$\delta n$ and $r/n\to0$ along a subsequence. Let
$\gamma=\min(\delta/2,1/8)$ and $m=\lfloor\mu-\gamma n\rfloor$.
Since $\mu\ge\mu_n(0)\ge3n/8$ for large $n$ by
Theorem~\ref{thm:location}, we have $m\ge n/8$. The hypothesised bound
gives $P_m\le B e^{-b\gamma^2 n}$. But \eqref{eq:early-obstruction}
gives $P_m\ge\exp(-o(n))$, since $y\log y\to0$ as $y=(r+1)/n\to0$.
This contradiction proves Theorem~\ref{thm:early}.

\section{Failure at small densities}\label{sec:deviation}

The proof of Theorem~\ref{thm:deviation} counts disjoint sets of
vertices that force errors. We charge the first error in each set
separately. When $q=3$ it can cost one fewer edge than the estimate
for the remaining errors would suggest.

\subsection{Where the errors occur}
For a finite simple graph $G$, write $V(G)$ for the least number of
monochromatic edges in a $q$-colouring and $e(G)$ for its edge count.
The following consequence of the maximum $q$-cut bound of
Nguyen van Ngoc and Tuza \cite{NT} identifies the sets to be counted.

\begin{lemma}\label{lem:surplus}
For $q\ge3$ there is a family $\mathcal F$ of pairwise disjoint
nonempty vertex sets such that
\[
 V(G)=\sum_{S\in\mathcal F} V(G[S])
\]
and, for every $S\in\mathcal F$,
\[
 V(G[S])\ge1,\qquad
 |S|+qV(G[S])\le e(G[S])+\mathbf 1_{\{q=3\}}.
\]
\end{lemma}

\begin{proof}
Take the vertex sets of the components of positive cost. Costs add
over components, so it suffices to prove a connected graph bound.
Set $b(H)=e(H)-qV(H)$. For a connected graph $H$ on $k$ vertices
we prove by induction that $b(H)\ge k-1$, with $b(H)\ge k$ if
$q\ge4$ and $V(H)>0$. A single vertex satisfies the assertion.

At a cut vertex, split $H$ into smaller connected induced graphs
meeting only at that vertex, with all edges in one piece or the other.
The costs add, since a permutation of the colours on one piece lets
optimal colourings agree at the common vertex. Hence the values of
$b$ add. The vertex counts sum to $k+1$, and positive cost on $H$
forces positive cost on some piece. The induction hypothesis gives
both bounds.

Assume henceforth that deleting any vertex leaves a connected graph.
If $v$ has degree $d$, an optimal colouring of $H-v$ extends to $v$
with at most $\lfloor d/q\rfloor$ extra errors by choosing a least
frequent colour among its neighbours. Therefore
\[
 b(H)\ge b(H-v)+(d\bmod q).
\]
If $d<q$, deletion preserves the cost and $d\ge1$, so induction
suffices. We may assume minimum degree at least $q$. If any degree
has nonzero remainder, the displayed inequality gives $b(H)\ge k-1$.
For $q\ge4$, if $V(H-v)>0$ then induction gives $b(H-v)\ge k-1$.
If $V(H-v)=0$, the minimum degree of $H-v$ is at least $q-1$, so
$b(H-v)=e(H-v)\ge k-1$. Either way $b(H)\ge k$.

Suppose every degree is divisible by $q$. Fix $v$ and put $J=H-v$.
There is a neighbour $u$ of $v$ for which $J-u$ is connected. To
see this, choose a vertex $a$ of $J$ and a nonempty union $U$ of
components of $J-a$ with $|U|$ minimal over all such choices. Since $H-a$ is
connected, some $u\in U$ is adjacent to $v$. If $J-u$ is disconnected,
take a component $D$ of $J-u$ avoiding $a$. The set $D\setminus U$
has no edge in $J$ to $U$, by the definition of $U$, and none to
the rest of $J$ outside $D\cup U$, by the definition of $D$.
Connectivity of $J$ forces $D\subseteq U$. Since $u\in U\setminus D$,
this contradicts minimality with $u$ in place of $a$.

Simplicity gives $\deg_J(u)=\deg_H(u)-1$. Applying the extension
inequality twice and then induction gives
\[
 b(H)\ge b(J-u)+q-1\ge k-3+q-1.
\]
This is at least $k-1$ for $q=3$ and at least $k$ for $q\ge4$.
\end{proof}

\subsection{An upper bound from disjoint sets}
Put $A=A_q(n,u)$, $h=\one_{\{q=3\}}$ and
\[
 T=\frac1{(4q)^q A},\qquad w_k=\frac{k}{8n},\qquad
 p_k=u e^{k/16}w_k^k \qquad(1\le k\le n).
\]
For a set of $k$ vertices spanning $e\ge k+qd-h$ edges with
$1\le d\le u$, we claim
\begin{equation}\label{eq:charge}
 T^d\le p_k w_k^{-e}.
\end{equation}
Indeed, the first unit and the remaining units satisfy, respectively,
\[
 T w_k^{q-h}\le u\left(\frac{k}{32q}\right)^{q-h}
                  \le u e^{k/32},\qquad
 (T w_k^q)^{d-1}\le
 \left(\frac{k}{32qu}\right)^{q(d-1)}\le e^{k/32}.
\]
For the first bound use $A\ge1/(n^2u)$ when $q=3$, and otherwise
$A\ge(u/n)^q$. For the second use $A\ge(u/n)^q$ in every case.
The exponential comparisons follow from $j!\le b^j$ for $0\le j\le b$
and the exponential series. This proves \eqref{eq:charge} since
$w_k\le1$.

For a word $x$ write $e_x(S)$ for the number of draws inside $S$,
counting multiplicity. Define
\[
 Z(x)=\sum_{\mathcal F}
       \prod_{S\in\mathcal F}p_{|S|}\,w_{|S|}^{-e_x(S)},
\]
over all families of disjoint nonempty vertex sets, including the
empty family. Whenever $x$ is simple and $V(x)\ge u$ we have
$Z(x)\ge T^u$. This is immediate for $T\le1$. For $T>1$, take the
family in Lemma~\ref{lem:surplus} and apply \eqref{eq:charge}
with $d=\min(u,V(x[S]))$ on each set. The sum of these $d$'s is
at least $u$.

Take independent draws. For a fixed family one draw can be inside
at most one set. Its probability of being inside a particular set
of size $k$ is at most $(k/n)^2$. The expected factor contributed
by a single draw is therefore at most
\[
 1+\sum_{S\in\mathcal F}\frac{(|S|/n)^2}{w_{|S|}}
 \le \exp\left(\frac8n\sum_{S\in\mathcal F}|S|\right).
\]
Independence and $8m\le n$ bound the expected product of the random
factors by $\prod_{S\in\mathcal F}e^{|S|}$. We may then drop the
disjointness condition to get
\[
 \E Z(X_m)
 \le \prod_{\varnothing\ne S\subseteq[n]}(1+p_{|S|}e^{|S|})
 \le \exp\left(\sum_{k=1}^n\binom nk p_k e^k\right)
 \le e^{100u}.
\]
Indeed $\binom nk(k/n)^k\le(1+k/n)^n\le e^k$ and
$e^{2+1/16}/8<99/100$. By \eqref{birth}, conditioning on simplicity
costs at most $e^8$. Thus $P_m\le e^{8+100u}T^{-u}$, proving
\eqref{eq:costupper}.

\subsection{Failure on a small set of vertices}

We prove \eqref{eq:costdense}. Fix $q\ge3$ and $a,\varepsilon>0$.
The large-budget limit
$c_q(t)/t\to q$ lets us choose integers $D\ge2$, $\Gamma\ge1$ with
\[
 c_q(D)<\Gamma\le(q+\varepsilon/2)D .
\]
Indeed, take $D$ sufficiently large and $\Gamma=\lfloor c_q(D)\rfloor+1$.
For $k=\lfloor u/D\rfloor+1$ and $L=\Gamma k$ we have
\[
 u\le Dk,\qquad k\le u,\qquad L\le(q+\varepsilon)u
\]
for all sufficiently large $u$. A uniform simple graph with $k$
vertices and $L$ edges exceeds budget $Dk$ with probability tending
to one, by Theorem~\ref{thm:location} at density $\Gamma$. Take $u$ large
enough that this probability is at least $1/2$ and $k\ge4\Gamma+4$.

Set
\[
 \delta=\min\left\{\frac1{12},\frac{\min(a,1)}{4\Gamma D}\right\},
 \qquad M=\min(m,n).
\]
Suppose $u\le\delta n$ and $m\ge an$. Then $12k\le n$ and
$2L\le M$. Fix a set of $k$ vertices. Require that $L$ of the
first $M$ edges lie within this set and that all other edges of
the prefix lie within its complement. Each choice of the internal
positions and the two simple edge sequences gives a distinct
prefix. If the internal graph exceeds budget $Dk$, any colouring
of the full graph already exceeds budget $u-1$ by time $M$.

Count oriented edges, forbidding both orientations of each edge
already drawn. Each internal choice has at least
$k(k-1)-2L\ge k^2/2$ possibilities. Each external choice has at least
\[
 (n-k)(n-k-1)-2M\ge n^2(1-6k/n)\ge n^2 e^{-12k/n}
\]
possibilities. The last inequality follows from
$(1-x)(1+2x)\ge1$ for $0\le x\le1/2$. There are at most $n^{2M}$
unrestricted prefixes. Since $\binom ML\ge(M/(2L))^L$ and $M\le n$,
\[
 P_m\ge \frac12 e^{-12k}
  \left(\frac{M}{2L}\frac{k^2}{2n^2}\right)^L
 \ge \frac12 e^{-12k} \left(\delta\frac{u}{n}\right)^L .
\]
The second inequality uses $L=\Gamma k$, $Dk\ge u$ and
$M\ge 4\delta\Gamma Dn$. Finally $L\le\Gamma u$ and
$L\le(q+\varepsilon)u$ give
\[
 P_m\ge \left(c (u/n)^{q+\varepsilon}\right)^u,
 \qquad c=\tfrac12 e^{-12}\delta^\Gamma .
\]

\subsection{Planting disjoint four-cliques}

\begin{proof}[Proof of \eqref{eq:costcliques}]
Choose an integer $B\ge\max\{256,2/a\}$ and put
$\ell=\lfloor n/B\rfloor$, $\delta=1/(6B)$.
For $1\le u\le\delta n$, we have
$\ell+6u\le2n/B\le\min\{n/128,m\}$.

Draw edges independently and uniformly from the $N=\binom n2$ possible
pairs. Let $W_j(s)$ be the probability that the word of length $s$ is
simple, contains at most $j$ copies of $K_4$, and forces at least
$j$ monochromatic edges in every three-colouring. The independent
sampling estimates used for \eqref{eq:joint-window} give
\[
   W_0(\ell)\ge e^{-8}-4/n^2\ge\theta,\qquad \theta=e^{-8}/2,
\]
for all large $n$, since a three-colourable graph contains no $K_4$.

Take $0\le j<u$ and $s=\ell+6j$. Count all ways of marking one
four-clique in a word satisfying the conditions for $W_{j+1}(s+6)$,
giving zero to other words. The expected count is at most
$(j+1)W_{j+1}(s+6)$. For a lower bound, start with a word counted
by $W_j(s)$. At least $n-2s\ge n/2$ vertices are unused, giving at least
$(n/4)^4/24$ choices of a four-set for large $n$.
Insert the six edges on that set into distinct positions of the longer
word. The planted clique is isolated, so it creates exactly one additional
four-clique and forces at least one additional monochromatic edge.
The marked output determines both the shorter word and the positions of
the inserted edges, because each edge occurs only once. Thus
\[
  (j+1)W_{j+1}(s+6)
  \ge \frac{(s+6)_6}{N^6}\frac{(n/4)^4}{24}\,W_j(s)
  \ge \frac{c_B}{n^2} W_j(s),
\]
where $(s+6)_6=(s+6)\cdots(s+1)$ and $c_B=1/(24\cdot4^4 B^6)$.
Here $s+1\ge n/B$ and $N\le n^2$.

Since every $j+1\le u$, iteration gives
\[
  W_u(\ell+6u)\ge\theta\left(\frac{c_B}{n^2u}\right)^u
      \ge\left(\frac{\theta c_B}{n^2u}\right)^u .
\]
The event requires simplicity, so conditioning on simplicity can only
increase its probability. Failure persists when edges are added up to
time $m$, proving the estimate.
\end{proof}

\subsection{Logarithmic asymptotics}
Let $an\le m\le n/8$, $1\le u=o(n)$ and take $\eta>0$.
In the range $A_q(n,u)=(u/n)^q$ use \eqref{eq:costdense} with
$\varepsilon=q\eta$. Its condition $u\ge U$ holds eventually for
$q\ge4$ by hypothesis. For $q=3$ in this range we have $u^4\ge n$,
so the same is true. When $q=3$ and $A_q(n,u)=1/(n^2u)$ use
\eqref{eq:costcliques}, which includes bounded $u$. In both cases
\[
 (c A_q(n,u)^{1+\eta})^u\le P_m\le(C_q A_q(n,u))^u
\]
for all large $n$. As $A_q(n,u)\to0$, taking logarithms and then
letting $\eta$ decrease to zero proves \eqref{eq:rate}.

\section{The leading term at a fixed budget}\label{sec:fixed}

Pittel, Spencer and Wormald \cite[Theorem~1]{PSW} gave the upper
bound $O(n^{-a(q)})$ for a nonempty $q$-core when
$2m/n\le\gamma_q-n^{-\delta}$, where $\gamma_q$ is the average
degree threshold for a giant $q$-core and $0<\delta<1/2$ is fixed.
Their proof identifies cores of size $q+1$ as the dominant
contribution to the small-core expectation. Their estimate implies
the same upper bound for failure at zero budget in a wider range
than the small densities used here. Theorem~\ref{thm:fixed} counts
the leading contribution to colouring failure at each fixed
budget.

We prove Theorem~\ref{thm:fixed}. Keep $q,u$ fixed. Some finite
simple graph has cost at least $u$, for example by
\eqref{eq:early-obstruction}. The removal argument below then
supplies a witness. Its excess is positive by the degree sum.
Consequently the search defining $A=A(q,u)$ terminates.

\subsection{When a witness is unique}

Let $G$ be the simple graph exposed through time $m$ and $C$ its
$q$-core, with $s$ vertices and $t$ edges. The union of all vertex
sets inducing minimum degree at least $q$ has the same property,
since every vertex retains its neighbours from any set containing
it. Every strict superset of this union therefore contains a vertex
of degree less than $q$ in the induced graph, necessarily outside
the union. Deleting such a vertex preserves the minimum cost, since
an optimal colouring of the remaining graph extends by a colour
absent from its neighbourhood. Iteration gives $V(G)=V(C)$.

On failure, $C$ is a nonempty witness. In particular $2t\ge 3s$,
so $s\le 2(t-s)$ and $t-s\ge A$. Selecting the positions of all
edges of $C$ gives a simple word on its vertices. Let $Z_A$ count
sets of positions whose edges form a witness of excess $A$, with
vertices taken to be the endpoints of the selected edges. Any
such witness lies in $C$, since its vertices induce minimum degree
at least $q$ in $G$. If it has $k$ vertices, the $s-k$ remaining
vertices of $C$ have degree at least three, and each edge outside
the witness contributes at most twice to their degree sum. Hence
\[
 2t\ge 2(k+A)+3(s-k).
\]
When $t-s=A$ this forces $k=s$, and all $t$ edges must be selected.
Thus $Z_A=1$ on failure at minimum core excess. On success $Z_A=0$
by monotonicity of the cost.

For $s>0$, there are at most $s^2$ positions occupied by core
edges. For each $k\le 2A$ a witness uses $k+A\le 3A$ positions,
so $Z_A\le (2A+1)s^{6A}$. Writing $F=\{V(G)\ge u\}$, we obtain
the pointwise bound
\begin{equation}\label{eq:fixed-core-error}
 |Z_A-\one_F|+\one_{F\cap\{t-s\ne A\}}
 \le (2A+3)s^{6A}\one_{\{s>0,\ t\ge s+A+1\}} .
\end{equation}

\subsection{The cost of extra marks}
Use the family sum $Z$ of Section~\ref{sec:deviation} with the
weight parameter there set to one. For any vertex set of size
$s>0$ spanning $t\ge s+b$ edges, the singleton family consisting
of this set contributes
\[
 e^{s/16}\left(\frac{8n}{s}\right)^{t-s}
 \ge e^{s/16}\left(\frac{8n}{s}\right)^b.
\]
For fixed nonnegative integers $b,j$ this is at least
$c_{b,j}n^b s^j$, since $s^{b+j}\le 16^{b+j}(b+j)!\, e^{s/16}$.
The expectation of $Z$ in the simple model is at most $e^{108}$
by \eqref{birth} and Section~\ref{sec:deviation}. Apply this
bound to the core with $b=A+1$ and $j=6A$. By
\eqref{eq:fixed-core-error},
\[
 |\E Z_A-P_m|+\Pp(F\cap\{t-s\ne A\})=O(n^{-A-1}).
\]
The power of $s$ matters here. A bound on the probability
of excess above $A$ alone would not control the expected number
of times a failing graph is counted.

\subsection{Counting the witnesses}

Take $n\ge2A$ and $t=k+A$ for $0\le k\le 2A$. For each $k$-set of vertices, fix a bijection from
the labels onto that set. Relabelling a word preserves the degrees
on its support and the minimum cost, since colourings restrict to
the support and extend arbitrarily over isolated vertices. Reversing
the bijection recovers the word. Each word has a unique support,
so exactly $\binom nk W_k$ words on $n$ vertices qualify.

Write $N=\binom n2$ and $(b)_t=b(b-1)\cdots(b-t+1)$. Suppose
$m\le N$. For any set of $t\le m$ positions, permuting the positions to the front
preserves the uniform law. The selected word is therefore uniform
over $2^t(N)_t$ possibilities, since after $i$ edges there are
$N-i$ unused pairs, each with two orientations. Summing over the
choices of positions gives
\begin{equation}\label{eq:fixed-count}
 \E Z_A=\sum_{\substack{0\le k\le 2A\\k+A\le m}}
    \binom m{k+A}\binom nk\frac{W_k}{2^{k+A}(N)_{k+A}}.
\end{equation}
For $k+A>m$ no position set contributes. For fixed $A$ and all
large $n$, the denominators are positive for every $k\le2A$, so
we may include these terms with $\binom m{k+A}=0$.

\subsection{Evaluating the first moment}
For $k\le2A$ put $t=k+A$ and $d=m/n$. Write
\[
 X=\frac{(m)_t}{n^t},\qquad Y=\frac{(n)_k}{n^k},\qquad
 Z=\frac{2^t(N)_t}{n^{2t}}.
\]
The contribution from $k$ vertices to the first moment, multiplied
by $n^A$, is
\[
 n^A\binom mt\binom nk\frac{W_k}{2^t(N)_t}
 =\frac{W_k}{k!\,t!}\frac{XY}{Z}.
\]

For an integer $b\ge0$, suppose $0\le h\le 2/n$, $hb\le y\le1$
and $y-hb\le1/n$. Then
\[
 0\le y^j-h^j(b)_j\le j^2/n .
\]
Indeed, replace the factors of $y^j$ successively by
$h\max\{b-i,0\}$ for $0\le i<j$. Each replacement decreases the
product by at most $(1+2i)/n$. This applies even when $b<j$.
For $X,Y,Z$ take $y=d,1,1$, respectively, using $2N/n^2=1-1/n$.
Use $h=1/n$ for $X,Y$ and $h=2/n^2$ for $Z$.
Thus $XY$ and $d^t Z$ both lie between $d^t-(t^2+k^2)/n$
and $d^t$, and $Z\ge1/2$ for all large $n$. Hence
\[
 \left|\frac{XY}{Z}-d^t\right|\le\frac{2(t^2+k^2)}n .
\]
Summing gives an error of $O(n^{-1})$ in the scaled first moment,
uniformly for $0\le m\le n/8$. This proves \eqref{eq:leading}.
Some $W_k$ is positive by the definition of $A$, so
$L_{q,u}(d)>0$ for $d>0$.

\section{The core conditional on failure}\label{sec:fixedcore}

To turn the leading term into a description of the graph
given failure, we must show that larger cores contribute
negligible probability and identify the minimisers of excess.

\subsection{Identifying the exponent}
Write $A$ for the minimum excess at fixed $q\ge3$ and $u\ge1$. The leading
polynomial has nonnegative coefficients and is positive at every
positive density. For $0<d_0\le m/n\le1/8$ its values at $d_0$ and
$1$ bound its value at $m/n$ from below and above.
The uniform expansion therefore gives a failure probability of order
$n^{-A}$ uniformly for $d_0n\le m\le n/8$, for each fixed $d_0>0$.
To identify $A$ it suffices to compare powers at
$m=\lfloor n/D\rfloor$ for a sufficiently large fixed integer $D$,
since then $m/n\ge 1/(2D)$ for all large $n$.

For $u=1$ the early bound in Section~\ref{sec:joint} and the lower
bound in Section~\ref{sec:obstruction} from planting
$K_{q+1}$ give the order $n^{-(q+1)(q-2)/2}$. For $q=3$ and
fixed $u$, the inequality $n\ge u^4$ gives
$(u/n)^3\le 1/(n^2u)$. The sparse deviation upper bound and the
lower bound from disjoint copies of $K_4$ therefore give the order
$n^{-2u}$. Since distinct powers of $n$ cannot have the same
order, $A=(q+1)(q-2)/2$ for $u=1$ and $A=2u$ for $q=3$.

\subsection{Which cores attain the minimum excess?}

Suppose that failure occurs and the $q$-core $C$ has the minimum
excess $A$. Write $s$ and $t$ for its numbers of vertices and
edges. For $u=1$, the core is nonempty and has minimum degree at
least $q$, so $s\ge q+1$. The degree sum gives
\[
 (q-2)s\le 2(t-s)=2A=(q-2)(q+1).
\]
Since $q\ge3$, this forces $s=q+1$. Each vertex is adjacent to
all the others, so $C$ is a copy of $K_{q+1}$.

For $q=3$, consider a connected component $D$ of $C$ with $k$
vertices, $e$ edges and minimum cost $j=V(D)$. We have $k\ge4$
and $2e\ge3k$. The bound for the maximum
$3$-cut of a connected graph in the proof of Lemma~\ref{lem:surplus}
gives
$e-k\ge3j-1$. Consequently
\[
 e-k\ge\max\{k/2,3j-1\}\ge2j.
\]
If $e-k=2j$, then $j\le1$ by the cut bound and $j\ge1$ by
the degree sum. Thus $j=1$, $k=4$ and $e=6$, so $D$ is a copy
of $K_4$.

Excess adds over components. Minimum cost does too, since each
component can be coloured independently. Hence
\[
 2u=A=t-s\ge2V(C)\ge2u.
\]
Equality holds in every component, and $V(C)=u$. Thus the core
consists of $u$ disjoint copies of $K_4$.

\subsection{The explicit coefficient}
Suppose $u=1$ or $q=3$, and write $b=q+1$, $h=\binom b2$.
A witness using all its labels is its own $q$-core. At minimum
excess it therefore consists of $u$ disjoint $b$-cliques.
Conversely each such union has minimum degree $q$, forces
at least one error per clique and has excess $u(h-b)=A$.

Only $k=ub$ can contribute to $L_{q,u}$. On these labels the
cliques determine their vertex partition uniquely, since the block
of a vertex consists of that vertex and its neighbours.
Ordering the labels and then forgetting the orders within and
among the blocks gives $k!/((b!)^u u!)$ partitions. For each
partition the $t=uh=k+A$ edges admit $t!$ orders and $2^t$
orientations. Hence
\[
 W_k=\frac{k!\,2^t t!}{(b!)^u u!}.
\]
Substitution gives \eqref{eq:clique-coefficient}.

\subsection{Conditioning on failure}
For $d_0n\le m\le n/8$ the probability of failure is bounded
below by $c n^{-A}$ for some $c>0$. Divide the joint exception
bound in Theorem~\ref{thm:fixed} by this probability. The
conditional probability of any other core excess is $O(1/n)$,
which proves Theorem~\ref{thm:fixedcore}.

\section{Comparing the sampling rules}\label{sec:sampling}

Aronow and Lopatto \cite[Lemma~A.7(a)]{AL} condition on
simplicity. Carenini \cite[proof of Theorem~2.1]{C} bounds
the expected number of repetitions up to a linear horizon,
and Liu \cite[Section~2.3]{L} bounds its second moment.
Removing repeated edges preserves proper colourability. At
positive budgets their multiplicities matter. Liu \cite[(6.5)]{L}
compares expected costs at a fixed number of draws. To compare
failure times we replace one draw at a time and estimate the
contribution of a repeated edge that causes failure.

\subsection{One more draw without replacement}
To prove Theorem~\ref{thm:sampling}, we interpolate by increasing
the length of the simple prefix one step at a time. Let $k<N$ and
$d\ge0$. Write $Y$ for the graph after $k$ simple edges and $d$
independent draws. Let $B_{k,d}$ be the expected number of edges
of the simple prefix whose repetition in $Y$ would cross the
budget, counting zero if $Y$ is already infeasible. Put
$r^-=\max(r-1,0)$ and write $\widehat P_m(r)$ to show the budget.

\begin{proposition}\label{prop:repeat}
For $n\ge2$, $k<N$ and $k\le\Gamma n$, set $j=k+d$. Then
\begin{align}
 B_{k,d}
 &= k(S_{k,d}-S_{k+1,d})-N(S_{k,d+1}-S_{k+1,d}),\notag\\
 0\le B_{k,d}
 &\le e^{8\Gamma^2}r\big(\widehat P_j(r^-)-\widehat P_j(r)\big).
 \label{eq:repeat-step}
\end{align}
\end{proposition}

\begin{proof}
Among the $N$ possible next edges, $k$ belong to the simple prefix.
Conditional on avoiding those edges a uniform draw may be made just
after the prefix, before the other $d$ independent draws. Thus
\[
 N S_{k,d+1}= k S_{k,d}-B_{k,d}+(N-k)S_{k+1,d}.
\]
If the cost of $Y$ equals $r$, every pair that causes a crossing is
monochromatic in every optimal colouring. At most $r$ such pairs
occur in the prefix. No pair can cause a crossing at another cost.
For $r>0$ bound the probability of cost $r$ by conditioning $j$
independent draws on simplicity of their first $k$ draws. Equation
\eqref{birth} gives the claimed factor. For $r=0$ no used edge
can cause a crossing.
\end{proof}

\subsection{Charging a change to a crossing}
Let $\widehat\Delta_j(r)=\widehat P_{j+1}(r)-\widehat P_j(r)$,
with $\widehat\Delta_{-1}(r)=0$. In an independent word of length
$j$ and cost $r>0$, mark any error of an optimal colouring. Removing
it reduces the optimum by exactly one. Counting all positions whose
removal does this gives
\[
 r\big(\widehat P_j(r^-)-\widehat P_j(r)\big)
 \le j\,\widehat\Delta_{j-1}(r^-).
\]
Indeed, after deletion of a specified position its edge is an
independent draw tested against the remaining $j-1$ draws. This
inequality includes $j=0$ and $r=0$.

For $j+1\le\Gamma n$ we also have
\[
 0\le S_{k,d}-S_{k,d+1}\le e^{8\Gamma^2}\widehat\Delta_j(r)
\]
by conditioning on a simple prefix. By \eqref{eq:repeat-step},
\[
 (N-k)(S_{k,d+1}-S_{k+1,d})=k(S_{k,d}-S_{k,d+1})-B_{k,d}.
\]
Take $n$ large enough that $\Gamma n<N/2$. With $m=j+1$, telescope
over any part of the diagonal from $(k,d+1)$ to $(m,0)$. There
are at most $m$ steps, and $m^2/N\le4\Gamma^2$. Since
$S_{m,0}=1-P_m$, we obtain
\begin{equation}\label{eq:sample-diagonal}
 |S_{k,m-k}-(1-P_m)|\le
  8\Gamma^2 e^{8\Gamma^2}
  \big(\widehat\Delta_{m-1}(r)+\widehat\Delta_{m-2}(r^-)\big)
\end{equation}
for $1\le m\le\Gamma n$ and $0\le k\le m$. At $m=0$ the error is
zero. With $k=0$, summing over $m$ gives a constant bound since
each sequence of crossing probabilities sums to at most one.

Each independent jump in \eqref{eq:sample-diagonal} is
$O_\Gamma(n^{-1/2})$ uniformly over $r$ and $q\ge3$. Indeed,
apply \eqref{leaf} in the independent model with the success
indicator. By \eqref{isolates}, replacing the isolate fraction
and the share of oriented leaves by their common mean costs
$O(n^{-1/2})$ by Cauchy--Schwarz. Their mean is bounded away from
zero for $m\le\Gamma n$. This proves the mixed comparison.

\subsection{Summation and quantiles}

To complete Theorem~\ref{thm:sampling}, fix $q$ and $R$ and set
$\Gamma=4\Gamma_0$ as in Section~\ref{transfer}. For $m\le\Gamma n$,
taking $k=0$ gives the pointwise comparison since
$S_{0,m}=1-\widehat P_m$. For $m\ge\Gamma n$, the long-horizon
bound of Section~\ref{transfer} gives survival probabilities at
most $e^{-m/(16q)}$, taking simple survival to be zero past $N$.
The geometric tail completes both global estimates.

Fix $0<u<1$ and put $\epsilon=\sup_m|P_m-\widehat P_m|$.
Since $P_{N+1}=1$ and $\epsilon<1-u$ for large $n$, the quantile
$j=\widehat K(u)$ exists. Write $k=K(u)$. For $\ell\in\{j,k\}$,
\[
 P_\ell\ge u-\epsilon,\qquad P_{\ell-1}<u+\epsilon .
\]
Since $\epsilon=O(n^{-1/2})$, Chebyshev's inequality and
\eqref{meancomp} give $|\ell-\mu|=O_u(\sqrt n)$.
The upper bound in \eqref{atom} then gives
$|P_\ell-u|=O_u(n^{-1/2})$. Summing the lower bound in
\eqref{atom} between the quantiles yields
\[
 b_u |j-k|/\sqrt n\le |P_j-P_k|=O_u(n^{-1/2}),
\]
which proves the asserted bounded displacement.

\section{The displacement of the mean}\label{sec:samplemean}

The uniform bound on the distribution functions loses too
much when summed over a linear interval. We separate the
delay from repetitions and the cost of repeated errors before
summing.

\subsection{Summing over the lengths of the simple prefix}
We prove Theorem~\ref{thm:samplemean}. Write $g_m=1-P_m$ and
$\widehat g_m=1-\widehat P_m$. Choose a fixed integer
$\Gamma\ge 4\Gamma_0$ as in Section~\ref{transfer}, and put
$L=\Gamma n<N$ for large $n$. Define
\[
 T_m=\sum_{k=0}^m k S_{k,m-k}.
\]
For $1\le m\le L$, sum the identity in \eqref{eq:repeat-step}
over $k+d=m-1$. The differences $S_{k,d+1}-S_{k+1,d}$
telescope from $\widehat g_m$ to $g_m$. In the remaining terms
an extended prefix of length $i=k+1$ has weight $i-1$.
Consequently
\[
 N(\widehat g_m-g_m)
 =T_{m-1}-T_m+\sum_{k=1}^m S_{k,m-k}
   -\sum_{k+d=m-1} B_{k,d}.
\]
Here $T_0=0$. To sum over $m$, use \eqref{eq:sample-diagonal}
and the fact that each sequence of crossing probabilities has
total mass at most one. With $D=8\Gamma^2 e^{8\Gamma^2}$,
\[
 \sum_{m=1}^L\sum_{k=1}^m |S_{k,m-k}-g_m|
 \le D\sum_{m=1}^L m\big(\widehat\Delta_{m-1}(r)
                         +\widehat\Delta_{m-2}(r^-)\big)
 \le 2DL.
\]
Conditioning on simplicity of the first $k$ draws and applying
\eqref{birth} gives $S_{k,L-k}\le e^{8\Gamma^2}\widehat g_L$.
For $m\ge L$, Section~\ref{transfer} gives
$\max(g_m,\widehat g_m)\le e^{-m/(16q)}$, taking $g_m=0$ beyond
$N$. Thus $0\le T_L\le L^2 e^{8\Gamma^2-L/(16q)}$, the survival
series for $\widehat\mu$ converges and the tails of both mean
sums beyond $L$ are exponentially small. Summing the identity
and using $L/N=O(n^{-1})$ gives
\begin{equation}\label{eq:mean-interpolation}
 \widehat\mu-\mu
 =\frac1N\sum_{m=1}^L m g_m
  -\frac1N\sum_{k+d<L} B_{k,d}+O(n^{-1}).
\end{equation}

\subsection{The contribution of repeated pairs}
The first sum in \eqref{eq:mean-interpolation} can be extended to
$N$ at exponentially small cost. For each value of $H$, including
$N+1$, the sum of the indices $m<H$ equals $H(H-1)/2$. Hence
\[
 \frac1N\sum_{m=1}^N m g_m
 =\frac{\mu^2-\mu+\Var H}{n(n-1)}
 =\left(\frac\mu n\right)^2+O(n^{-1}),
\]
using $\mu=O(n)$ and \eqref{meancomp}.

When $r=0$, every $B_{k,d}$ vanishes. For $r\ge1$, let $N_r$
count visits to cost $r$ through time $L$ in the independent
process. By \eqref{stage} and \eqref{emom},
\[
 r\,\E N_r^2\le L\,\E A_{r-1,L-1}^2\le C L,
 \qquad r\,\E N_r\le C\sqrt{Lr}.
\]
For each $j<L$ there are $j+1\le L$ choices of prefix length,
and $\widehat P_j(r-1)-\widehat P_j(r)$ is the probability of
cost exactly $r$ after $j$ independent draws. Thus
\eqref{eq:repeat-step} gives
\[
 0\le\frac1N\sum_{k+d<L} B_{k,d}
 \le e^{8\Gamma^2}\frac LN r\,\E N_r
 \le C\sqrt{r/n}.
\]
This term is subtracted in \eqref{eq:mean-interpolation}, so it
affects only the lower bound. In particular the absolute error
for proper colouring is $O(n^{-1})$. If $r=o(n)$,
Theorem~\ref{thm:location} gives $\mu/n\to c_q$, so the limiting
displacement is $c_q^2$.

\section{The correction for proper colourings}\label{sec:correction}

For proper colourings there is only a delay. We can therefore
resolve its effect at each step by comparing the successive
jumps to the jump at the target step.

\begin{proof}[Proof of Theorem~\ref{thm:correction}]
A repeated edge imposes no further constraint on a proper colouring.
Thus \eqref{eq:repeat-step} with $r=0$ gives the identity
\[
 N(S_{k,d+1}-S_{k+1,d})=kD_{k,d},\qquad
 D_{k,d}=S_{k,d}-S_{k+1,d}.
\]
Subtracting at consecutive prefix lengths yields
\[
 ND_{k,d+1}=kD_{k,d}+(N-k-1)D_{k+1,d}.
\]
Since $D_{k,0}=\Delta_k$, induction gives $D_{k,d}\ge0$ for
$k+d+1\le\Gamma n$ once $\Gamma n<N$.

We first bound the variation of the simple crossing probabilities.
For every $j\ge0$ with $j+2\le\Gamma n$,
\[
 |\Delta_{j+1}-\Delta_j|\le C/n.
\]
Indeed, if $256j\ge n$, apply Theorem~\ref{thm:differences} with
$D=256$ and order two. Otherwise $j+2\le n/128$ for large $n$.
Both masses are then at most $P_{j+2}=O_q(n^{-a(q)})$ by the
early bound in the proof of \eqref{eq:joint-window}, and $a(q)>0$.

Set $E_{k,d}=D_{k,d}-\Delta_{k+d}$. For $j=k+d$ the recursion gives
\[
 NE_{k,d+1}=kE_{k,d}+(N-k-1)E_{k+1,d}
     +k(\Delta_j-\Delta_{j+1})-\Delta_{j+1}.
\]
The last two terms together have absolute value at most $1+\Gamma C$
when $j+2\le\Gamma n$. The coefficients of the errors are nonnegative
and sum to $N-1$. Starting from $E_{k,0}=0$, induction gives
\[
 |E_{k,d}|\le d(1+\Gamma C)/N=O_{q,\Gamma}(n^{-1})
 \qquad(k+d+1\le\Gamma n).
\]
Telescoping at a fixed total number of draws gives
\[
 \begin{aligned}
 P_{m+1}-\widehat P_{m+1}
 &=S_{0,m+1}-S_{m+1,0}
   =\frac1N\sum_{k=0}^m kD_{k,m-k}\\
 &=\frac{\binom{m+1}2}{N}\Delta_m+O_{q,\Gamma}(n^{-1}).
 \end{aligned}
\]
Every summand is nonnegative and the sum of the weights is
$\binom{m+1}2/N=O_\Gamma(1)$.
\end{proof}

For any fixed $B>0$ and $|m-\mu|\le B\sqrt n$,
Theorem~\ref{thm:location} places $m$ between $n/4$ and $\Gamma n-1$
for some fixed $\Gamma$ and all large $n$. The coefficient of
$\Delta_m$ is then bounded below by $1/16$, while \eqref{atom}
gives $\Delta_m\ge b_B/\sqrt n$. Hence the correction is of order
$n^{-1/2}$ throughout this window.

\section{Discussion}

\subsection{Mathematical implications and limitations}

The square-root width describes movement between fixed
probability levels. Sampling with replacement shifts each fixed
interior quantile by only a bounded amount on this scale.
The restart experiment asks about a different time. It samples
a graph through a failure, so its bounded mean gives no
uniform estimate for every feasible starting graph.

For the question of Erd\H os and R\'enyi~\cite{ER}, the limiting
density determines the chromatic number away from the critical
densities. At $c_q$ every mixture of $q$ and $q+1$ occurs along
some sequence of edge counts. The width alone cannot specify
the mixture at $\lfloor c_q n\rfloor$. Near the mean, leaf
positions smooth the transition. Far below the mean, a small
dense subgraph can cause failure even when most vertices have
no part in it.

\subsection{Open questions and promising directions}

Is $\mu_n(0)\ge nc_q-O(\sqrt n)$? By \eqref{oneside},
\eqref{both} and the variance estimate, this asks whether proper
colourability at $\lfloor c_qn\rfloor$ has probability bounded
away from zero. A reverse splitting estimate would have to
control the benefit of edges between blocks near zero budget.
Even a bounded displacement on this scale leaves uniqueness
of the centred limit open. By Theorem~\ref{thm:profiles}, its
values on a set with a finite accumulation point would suffice.

Does the limiting cost grow linearly just above the threshold
for $q=3$~\cite{KM,L}? The bound $c_q(s)-c_q(0)=O(\sqrt s)$
would need to improve to $O(s)$. One could refine the marking
in~\eqref{stage} by separating errors whose removal changes the
optimal colourings. For the restart at $q=3$, Liu's clique
example~\cite[Appendix~D.2]{L} rules out uniform moments of order
above two. The second moment remains open. It may require
tracking overlaps between forced classes at different times.

For early failure at $q=3$, do the disjoint four-cliques of
Theorem~\ref{thm:fixedcore} persist for $1\ll u\ll n^{1/4}$?
The logarithmic rate in Theorem~\ref{thm:deviation} leaves the
typical witness undetermined. Counting only sets minimal for
their cost might extend the analysis beyond $m\le n/8$.

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) assisted with literature searches, the weighted
occupation estimate, the common shift and the early failure
bounds, as well as writing, Lean proofs and tests. Separate AI
reviews examined the arguments, sources and formal statements.
Computational tests included exact enumeration on finite graphs.
No human verification is claimed.

\subsection{Lean formalization}
The Lean~4 library \texttt{SparseColours}~\cite{leanSparseColours}
proves the main theorem and the extension theorems. It represents
the simple process by words of ordered pairs with distinct
unordered edges. Forgetting orientations gives the graph process
because every edge order has the same number of orientations.
Probabilities and expectations use finite averages. For the restart,
the bound is on the supremum of finite sums over the original
failure time and the fresh duration, with convergence of the diagonal
truncations. The uncapped mean with replacement is represented
by a convergent survival series in the range of Theorem~\ref{thm:samplemean}.
For the shift theorems, independence is expressed by
averaging over a separate string of fair coins.

The statement \texttt{MainAnswer} includes the width, variance
and restart estimates. The declarations \texttt{profile\_law},
\texttt{fixed\_core} and \texttt{sampling\_mean} concern the
subsequential limits, the conditional core and the mean shift,
respectively. The finite experiments and comparisons with
earlier results lie outside the formal proofs.


\begin{thebibliography}{99}
\raggedright

\bibitem{AF}
D. Achlioptas and E. Friedgut,
\emph{A sharp threshold for $k$-colorability},
Random Structures Algorithms \textbf{14} (1999), 63--70.
\href{https://doi.org/10.1002/(SICI)1098-2418(1999010)14:1\%3C63::AID-RSA3\%3E3.0.CO;2-7}{Article}.

\bibitem{AN}
D. Achlioptas and A. Naor,
\emph{The two possible values of the chromatic number of a random graph},
Ann. of Math. \textbf{162} (2005), 1335--1351.
\doi{10.4007/annals.2005.162.1335}.

\bibitem{APP}
G. Afendras, N. Papadatos and V. Papathanasiou,
\emph{An extended Stein-type covariance identity for the Pearson family
with applications to lower variance bounds},
Bernoulli \textbf{17} (2011), 507--529.
\doi{10.3150/10-BEJ282}.

\bibitem{AL}
P. M. Aronow and P. Lopatto,
\emph{Existence of the $q$-colorability threshold for sparse random graphs},
preprint (2026). \hexref{2610.00608v1}.

\bibitem{BGT}
M. Bayati, D. Gamarnik and P. Tetali,
\emph{Combinatorial approach to the interpolation method and scaling limits
in sparse random graphs},
Ann. Probab. \textbf{41} (2013), 4080--4115.
\doi{10.1214/12-AOP816}.

\bibitem{BR}
B. Bollob\'as and O. Riordan,
\emph{Counting dense connected hypergraphs via the probabilistic method},
Random Structures Algorithms \textbf{53} (2018), 185--220.
\doi{10.1002/rsa.20762}.

\bibitem{C}
G. Carenini,
\emph{A proof of the Achlioptas--Friedgut convergence conjecture},
preprint (2026). \arx{2611.21665v1}.

\bibitem{CSAT}
G. Carenini,
\emph{A polynomial scaling window for random $k$-SAT and a proof
of the satisfiability conjecture},
Electron. Colloquium Comput. Complex. (2026).
\href{https://eccc.weizmann.ac.il/report/2026/229/}{TR26-229}.

\bibitem{TC}
Chan Tin Ping,
\emph{The exact Erd\H os--R\'enyi colourability threshold from a single
fixed-point branch},
preprint (2026). \hexref{2612.04810v1}.

\bibitem{COMS}
A. Coja-Oghlan, C. Moore and V. Sanwalani,
\emph{MAX $k$-CUT and approximating the chromatic number of random graphs},
Random Structures Algorithms \textbf{28} (2006), 289--322.
\doi{10.1002/rsa.20096}.

\bibitem{CV}
A. Coja-Oghlan and D. Vilenchik,
\emph{The chromatic number of random graphs for most average degrees},
Int. Math. Res. Not. IMRN \textbf{2016} (2016), 5801--5859.
\doi{10.1093/imrn/rnv333}.

\bibitem{CDGS}
P. Contucci, S. Dommers, C. Giardin\`a and S. Starr,
\emph{Antiferromagnetic Potts model on the Erd\H os--R\'enyi random graph},
Comm. Math. Phys. \textbf{323} (2013), 517--554.
\doi{10.1007/s00220-013-1778-y}.

\bibitem{ER}
P. Erd\H os and A. R\'enyi,
\emph{On the evolution of random graphs},
Publ. Math. Inst. Hungar. Acad. Sci. \textbf{5} (1960), 17--61.
\href{https://static.renyi.hu/~p_erdos/1960-10.pdf}{Article}.

\bibitem{KM}
R. J. Kang and C. McDiarmid,
\emph{Impropriety and resilience of the chromatic number},
preprint (2026). \arx{2611.11280v1}.

\bibitem{L}
M. Liu,
\emph{Sudden freezing and the cost of colouring sparse random graphs},
preprint (2026). \hexref{2612.02289v1}.
\doi{10.5281/zenodo.25226868}.

\bibitem{MPW}
C. Mizgerd, W. Perkins and Y. Wang,
\emph{On the chromatic number of random triangle-free graphs},
Random Structures Algorithms \textbf{68} (2026), e70081.
\doi{10.1002/rsa.70081}.

\bibitem{NT}
Nguyen van Ngoc and Z. Tuza,
\emph{Linear-time approximation algorithms for the Max Cut problem},
Combin. Probab. Comput. \textbf{2} (1993), 201--210.
\doi{10.1017/S0963548300000596}.

\bibitem{Perkins}
W. Perkins,
\emph{Searching for (sharp) thresholds in random structures:
where are we now?},
Bull. Amer. Math. Soc. \textbf{62} (2025), 113--143.
\doi{10.1090/bull/1857}.

\bibitem{PSW}
B. Pittel, J. Spencer and N. Wormald,
\emph{Sudden emergence of a giant $k$-core in a random graph},
J. Combin. Theory Ser. B \textbf{67} (1996), 111--151.
\doi{10.1006/jctb.1996.0036}.

\bibitem{RR}
A. R\"ollin and N. Ross,
\emph{Local limit theorems via Landau--Kolmogorov inequalities},
Bernoulli \textbf{21} (2015), 851--880.
\doi{10.3150/13-BEJ590}.

\bibitem{Sen}
S. Sen,
\emph{Optimization on sparse random hypergraphs and spin glasses},
Random Structures Algorithms \textbf{53} (2018), 504--536.
\doi{10.1002/rsa.20774}.

\bibitem{leanSparseColours}
\leansource{SparseColours}{the square-root window for colouring sparse random graphs}{https://github.com/vltanh/network-science-open-questions/tree/165fda8fb2b3d5d420c3cd04bdc25cf7be69ca85/answers/packages/erdos1960.2-sparse-colours/lean}

\bibitem{W}
D. B. Wilson,
\emph{On the critical exponents of random $k$-SAT},
Random Structures Algorithms \textbf{21} (2002), 182--195.
\doi{10.1002/rsa.10050}. \arx{math/0005136v2}.

\end{thebibliography}
\end{document}